\documentclass[11pt,letterpaper]{article}
\pdftrailerid{\pdfmdfivesum file{\jobname.tex}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.45in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyvrb}
\makeatletter
\begingroup\catcode`\'=\active
\g@addto@macro\@noligs{\let'\textquotesingle}
\endgroup
\makeatother
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Chen's theorem with a prime below N to the power 0.915},
  pdfauthor={Wren Aquila},pdfsubject={Prime and almost-prime representations of even integers}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\rad}{rad}
\newcommand{\eqlink}[1]{\eqref{eq:#1}}
\newcommand{\seclink}[1]{Section~\ref{sec:#1}}
\newcommand{\appcert}{Appendix~\ref{app:cert}}
\newcommand{\pcite}[2]{\href{#1}{#2}}
\title{Chen's theorem with a prime below \texorpdfstring{\(N^{0.915}\)}{N to the power 0.915}}
\author{Wren Aquila}
\date{11 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Every sufficiently large even integer \(N\) has
\(\gg N^{0.915}/(\log N)^2\) representations as a prime below \(N^{0.915}\)
plus a squarefree integer with at most two prime factors, each at least
\(N^{0.093}\). The count is uniform in subintervals and prescribed residue
classes. For primes of size \(Y\) we estimate a signed sieve remainder at
level \(Y^{0.513}\). Switching to the reflected interval gives a second
remainder over prime products. For triples its level depends on the size
of the largest prime factor. A separate argument at the classical prime
level gives the same type of representation with \(p<N^{15/16}\). It uses
only direct completion on the switched products. The thresholds may be
Siegel-ineffective.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}
Chen proved that every sufficiently large even integer is the sum of a prime
and an integer with at most two prime factors \cite{chen}. For a representation
\(N=p+P_2\), one can also restrict the size of the prime summand. Cai
obtained \(p\le N^{0.95}\) in 2002 \cite{cai02}. Yingjie Li and Yingchun
Cai reduced the exponent to \(0.945\) \cite[Theorem~1.1]{licai}, and Cai
reached \(0.941\) in 2015 \cite{cai15}. Runbo Li obtained \(0.9409\)
in a 2024 manuscript \cite[Theorem~1.4]{li24}. At this endpoint,
Theorem~1.2 of arXiv:2309.03218v7 gives a squarefree complementary
summand on taking coefficients \(1,1\). Theorem~1.6 gives the corresponding
result in a prescribed residue class for polylogarithmic moduli \cite{li25}.
A December 2026 preprint by Rivis proposes a proof of the exponent
\(0.93935\) and presents it for specialist verification \cite{rivis}.

\begin{theorem}\label{thm:small}
Every sufficiently large even integer \(N\) has
\(\gg N^{0.915}/(\log N)^2\) representations
\[
 N=p+P_2,\qquad p<N^{0.915},
\]
where \(p\) is prime and \(P_2\) is squarefree with at most two prime
factors, each at least \(N^{0.093}\). The threshold may be ineffective.
\end{theorem}

Theorem~\ref{thm:small} lowers the exponent by \(0.026\) from Cai's
journal bound and by \(0.0259\) from Li's preprint. In the
centred problem one asks for \(\lvert p-N/2\rvert\le N^\kappa\), which
places both summands in the same interval. Cai obtained \(\kappa=0.970\)
in 2008 \cite{cai08}. Li also gives this exponent
\cite[discussion of (12) and Theorem~1.3]{li25}.

For the distribution estimates, Linnik's dispersion method \cite{linnik}
and the work of Fouvry and Iwaniec \cite[pp.~198--199]{fi} and of
Bombieri, Friedlander and Iwaniec \cite[Theorem~10]{bfi} give the relevant
precedents. The latter two works attain, up to an arbitrarily small loss,
the exponents \(9/17\) and \(4/7\) for primes up to \(x\) with well-factorable
weights at a fixed nonzero residue. Lichtman obtains a spectral level beyond
\(1/2\) with highly factorable weights, including a range uniform in a large
residue, and applies it to upper bounds for Goldbach representations and
twin primes \cite[Theorems~1.1, 1.2 and 1.7]{lichtman}.

In arXiv:2602.20917 and arXiv:2611.29075v1, Runbo Li treats products of divisor-bounded weights
\(\lambda_1(q_1)\lambda_2(q_2)\). For specified ranges of the two factor
sizes their bilinear estimates reach \(9/17-\epsilon\) and
\(8/15-\epsilon\), respectively
\cite[Theorem~1.1]{li26a}, \cite[Theorem~1.1]{li26b}.
They estimate the cumulative prime count at a fixed nonzero residue.
Here the residue \(N\) grows, the physical interval can have relative
length tending to zero, and the weight on the two modulus factors can
depend jointly on both. The error required below is measured against the
interval length divided by the prescribed stride.

\paragraph{Method.}
Write \(Y=N^u\) for the scale of the prime \(p\). Give \(N-p\) a weight determined by the number of its prime divisors in
\([N^{0.093},N^{0.2835})\). Only two configurations with three factors and one with four
require a further subtraction. Switching from \(p\) to the product
\(y=N-p\) in those three sums changes the natural density from
\(1/\log Y\) to \(1/\log N\). The resulting factor \(u\) enters each
subtraction. On the prime sum the level \(Y^{0.513}\) must accommodate a
prescribed prime divisor as large as \(N^{0.2835}\). On the switched sum the
shorter interval relative to \(N\) requires a separate choice of level for
each range of the largest factor. Propositions~\ref{prop:P}
and~\ref{prop:S} state the two signed estimates. Sections~\ref{sec:3}
through~\ref{sec:6} prove them, and \seclink{7} combines them. The
appendix gives the finite verification in integer arithmetic.

In the bilinear estimate we use a second Cauchy inequality and complete
the resulting finite sums, following Zhang \cite[Theorem~2]{zhang} and
Polymath8a \cite[Section~5]{polymath}. The direct estimate at full interval
length recovers two terms of their (5.36). For a short interval the
reciprocal phase from Poisson summation remains in each correlation.
Differencing at a divisor of the modulus goes back to Heath-Brown and to
Graham and Ringrose \cite{hbhybrid,gr}. We use the form of this argument
developed by Irving \cite[Section~4]{irving}.

\paragraph{The interval form.}
Put \(a=0.093\), \(b=0.2835\) and \(L=\log N\).
Write \(\Omega(n)\) for the number of prime factors with multiplicity
and \(P^-(n)\) for the least prime factor. The radical \(\rad(q)\)
is the product of the distinct prime divisors of \(q\), with \(\rad(1)=1\).
For a residue class \(B\bmod q\) let \(G\) count the primes \(p\in I\) in
that class for which
\[
 \mu^2(N-p)=1,\qquad \Omega(N-p)\le2,\qquad P^-(N-p)\ge N^a .
\]

\begin{theorem}\label{thm:uniform}
Fix \(D\ge0\). Let \(N\) be an even integer, \(0.915\le u\le1\), and
\(Y=N^u\). Let \(I\) be an open interval in \([Y/4,3Y/4]\) of length
\(H\ge Y^{0.99999}\). Suppose that
\[
 1\le q\le Y^{1/20000},\qquad \rad(q)\le L^D,\qquad (B(N-B),q)=1 .
\]
Define
\[
 V_{N,q}(z)=\prod_{\substack{2<\ell<z,\ \ell\ {\rm prime}\\ \ell\nmid Nq}}
                 \left(1-\frac1{\ell-1}\right),\qquad
 M_q=\frac{H V_{N,q}(N^a)}{\varphi(q)\log Y}.
\]
As \(N\to\infty\) through the even integers,
\begin{equation}\label{eq:1}
 G\ge (0.00012+o_D(1))M_q .
\end{equation}
The error is uniform in \(u,I,H,q,B\) over these ranges. The threshold may depend ineffectively on \(D\).
\end{theorem}

Taking \(q=1\), \(u=0.915\) and \(I=(Y/4,3Y/4)\) gives
Theorem~\ref{thm:small}, since \(Y/2\ge Y^{0.99999}\) eventually and
Mertens' theorem gives \(V_{N,1}(N^a)\gg1/L\).

\begin{theorem}[Classical prime level]\label{thm:classical}
Fix \(D\ge0\). For every sufficiently large even \(N\), put \(Y=N^{15/16}\).
Let \(I\subset[Y/4,3Y/4]\) be an open interval of length
\(H\ge Y^{0.99999}\). For every \(1\le q\le Y^{1/20000}\) with
\(\rad(q)\le(\log N)^D\) and every \(B\bmod q\) with \((B(N-B),q)=1\),
the count \(G\) satisfies
\[
 G\ge(0.000383+o_D(1))\,\frac{H V_{N,q}(N^{0.093})}{\varphi(q)\log Y}.
\]
The error is uniform in \(I,H,q,B\). The threshold may depend ineffectively
on \(D\). In particular there are
\(\gg N^{15/16}/(\log N)^2\) representations \(N=p+P_2\) with
\(p<N^{15/16}=N^{0.9375}\) prime and \(P_2\) squarefree with at most
two prime factors, each at least \(N^{0.093}\).
\end{theorem}

Theorem~\ref{thm:classical} has an independent proof. It uses the prime
level \(Y^{0.499860}\) from \seclink{3} and a single frequency interval
in the direct estimate for switched triples. We give the levels in
Section~\ref{sec:short} and finish the count in \seclink{7}.

\begin{remark}[Effectivity]
All three theorems are unconditional. To treat varying \(q\) in the small
conductors we apply Siegel's bound to real primitive characters whose
conductors divide a modulus with polylogarithmic radical. This can make
the thresholds ineffective. The coefficients in \eqlink{1} and
Theorem~\ref{thm:classical} come from explicit integral bounds.
\end{remark}

\begin{remark}[Sensitivity of the sieve at \(u=0.915\)]
With the switched levels fixed, the limiting lower coefficient changes
sign between relative prime levels \(0.51289954\) and \(0.51289956\).
Thus these weights need a prime level of about \(0.51290\), compared with
the \(0.513\) in the proof. On the first smooth cell the tests allow
\(0.513330\) and require \(d_p<0.513343\), as shown in \seclink{6}.
With the prime level fixed at \(0.513\),
lowering all 334 triple levels by \(0.000224\) leaves a positive
coefficient. A loss of \(0.000225\) makes it negative. The same signs
hold if the quartet level is lowered by the same amount. These tests
concern positivity at the endpoint. The uniform coefficient \(0.00012\)
in \eqlink{1} uses the unperturbed levels on all eleven bands.
Section~\ref{sec:sensitivity} gives the calculation.
\end{remark}

\section{A lower counting inequality}\label{sec:1}

Let \(k=[2,q]\), where brackets denote the least common multiple. Then
\(\varphi(k)=\varphi(q)\). There is a unique odd lift \(C\bmod k\) of
\(B\bmod q\). Both \(C\) and \(C_*=N-C\bmod k\) are units. We sieve with
the odd primes \(\ell\nmid kN\), which we call eligible. Write \(S_z(v)\)
for the indicator that \(v\) has no eligible prime divisor below \(z\).
For a prime \(p\in I\) in the prescribed class, \(v=N-p\) is a unit
modulo \(k\). If an odd prime divides both \(v\) and \(N\), it must
equal \(p\gg N^{0.915}>N^b\). Thus on the primes being counted,
\(S_{N^a}(v)\) detects ordinary roughness, and every prime divisor of
\(v\) in \([N^a,N^b)\) is eligible.

Call such a divisor a mark and write \(i(v)\) for the number of distinct
marks. On the rough integers use the weight \(1-i(v)/2\). For this weight
and its use in switching see
Matomäki and Zuniga-Alterman \cite[Section~7]{mz}. Its absolute value is
at most \(1+1/a\). Removing rough integers \(v\) divisible by a prime
square costs
\[
 O_a\!\left(\sum_{N^a\le\ell\le\sqrt N}
       \Big(\frac{H}{k\ell^2}+1\Big)\right)
 \ll_a (H/k)N^{-a}+\sqrt N=o(M_q).
\]
Indeed, a prime \(\ell\mid k\) cannot divide \(v\), and for each
remaining \(\ell\) the two congruences give one class modulo \(k\ell^2\).
Uniformly in our parameters,
\(H/k\gg N^{0.915(0.99999-0.00005)}=N^{0.9149451}\).
Mertens' theorem applied to the full odd-prime product gives
\(M_q\gg H/(\varphi(q)L^2)\) \cite[Chapter~2]{mvbook}.

Let \(S\) count primes \(p\in I\), \(p\equiv C\pmod k\), with
\(S_{N^a}(N-p)=1\). Write \(S_m\) for the part with the prime mark
\(m\mid N-p\), and \(B_{j,i}\) for the squarefree part with
\(\Omega(N-p)=j\) and \(i(N-p)=i\). When \(j\le2\) the weight is at
most one. When \(j\ge3\) it is positive only if \(i=0\) or \(i=1\).
Since \(4b=1.134>1\) and \(a+4b=1.227>1\), the only possible pairs
\((j,i)\) of this kind are \((3,0),(3,1),(4,1)\). The last case must be
kept, since \(a+3b=0.9435<1\). We obtain
\begin{equation}\label{eq:2}
 G\ge S-\tfrac12\sum_m S_m-B_{3,0}-\tfrac12 B_{3,1}
               -\tfrac12 B_{4,1}-o(M_q).
\end{equation}
The last weight occurs, for example, in
\(1\,336\,736=131\,071+5\cdot59\cdot61\cdot67\), where \(5\) is the only mark.
Order the factors increasingly in each \(B_{j,i}\) and switch to their
product \(y=\prod_{\nu=1}^j p_\nu\in N-I\), where
\(N-I=\{N-x:x\in I\}\). Now \(y\equiv C_*\pmod k\) and we use an
upper sieve for the primality of \(N-y\).
This interchange of the prime and the product is Chen's switching principle \cite{chen}.

\paragraph{The sieve weights.}
Write \(\lambda_d^\pm(Z,z)\) for the dimension-one Rosser coefficients.
Both have constant coefficient one. Otherwise \(d\) must be a product
of distinct eligible primes \(z>p_1>\cdots>p_j\). Its coefficient
is \(\mu(d)\) if
\[
 p_1\cdots p_{i-1}p_i^3<Z
\]
at every odd index \(i\) for the upper weight, or at every even index for
the lower weight. All other coefficients vanish. In each application
\(Z\ge z^2\), all divisors in the support satisfy \(d\le Z\), and
the divisor sums bracket \(S_z\) on every integer. The multiplicative
model has \(g(\ell)=1/(\ell-1)\) at eligible primes and zero elsewhere.
It satisfies the dimension-one hypothesis uniformly, since
\[
 \frac{V_{N,q}(w)}{V_{N,q}(z)}
 \le \frac{\log z}{\log w}\left(1+\frac{K_{\rm dim}}{\log w}\right)
 \qquad(2\le w\le z)
\]
by the Mertens product with eligible factors retained in the ratio.

Write \(s=\log Z/\log z\). Iwaniec's sieve with dimension one and
parameter two gives a lower bound \(V_{N,q}(z)(f_1(s)-o(1))\) and an upper
bound \(V_{N,q}(z)(F_1(s)+o(1))\) for the respective model sums
\(\sum_d\lambda_d^\pm g(d)\), uniformly on the compact ranges used here.
The cubic tests are his (3.6), and his (4.1)--(4.2) isolate the model sums
before estimating the distribution remainder \cite[Theorem~1 and Sections~3, 4, 9]{iwaniec}.
With \(E=2e^\gamma\), where \(\gamma\) is Euler's constant, the initial
values are \(sF_1(s)=E\) for \(1\le s\le3\) and \(f_1(s)=0\) for
\(1\le s\le2\). The continuation equations are
\[
 (sf_1(s))'=F_1(s-1)\quad(s>2),\qquad
 (sF_1(s))'=f_1(s-1)\quad(s>3).
\]
We use the normalization of Cai and Lu \cite[Lemmas~1--2]{cailu}.

\section{The two signed distribution estimates}\label{sec:2}

For a sequence of integers \(y\equiv C_0\pmod k\) with the weights
specified below, let \(A_d\) be its weighted count subject to
\(y\equiv N\pmod d\). Its model for eligible squarefree \(d\) is
\(J_0/(\varphi(q)\varphi(d))\). The sequence determines the integral
\(J_0\). We retain the signs of the sieve coefficients when estimating
the difference.

\begin{proposition}[The primes in \(I\)]\label{prop:P}
Under the hypotheses of Theorem~\ref{thm:uniform}, take \(y=p\in I\),
\(C_0=C\), and \(J_0=\int_I dy/\log y\). Let \([l,r]\) be a band in
Table~\ref{tab:bands} containing \(u\), and put \(Z=N^{0.513l}\).
For either choice
\[
 \lambda_d=\lambda_d^-(Z,N^a),\qquad
 \lambda_d=\sum_{\substack{m\mid d,\ N^a\le m<N^b\\m\ {\rm eligible\ prime}}}
                \lambda^+_{d/m}(Z/m,z_m),\qquad
 z_m=\min(N^a,\sqrt{Z/m}),
\]
and for every fixed \(A>0\), one has
\begin{equation*}\tag{P}\label{eq:P}
 \left|\sum_{d\le Z}\lambda_d
       \left(A_d-\frac{J_0}{\varphi(q)\varphi(d)}\right)\right|
       \ll_{A,D}\frac{H}{\varphi(q)L^A}.
\end{equation*}
When \(u=15/16\), the same estimates hold at \(Z=Y^{0.499860}\).
\end{proposition}

Here \(Z\le Y^{0.513}\). In the marked sum the upper polynomial sieves
\((N-p)/m\) and majorizes \(S_{N^a}((N-p)/m)\). Its primes are smaller
than \(m\), so its tests on \((N-p)/m\) agree with those on \(N-p\)
whenever \(m\mid N-p\). Each \(d\le N^{0.513}\) permits at most
\(\lfloor0.513/0.093\rfloor=5\) choices of the mark. These two coefficient
sequences supply the first two terms of \eqlink{2}.

\begin{proposition}[Prime products in \(N-I\)]\label{prop:S}
Under the same hypotheses, take independent prime factors in a box meeting
one of the ordered triple or quartet regions of \eqlink{2}, with the
partition weights of \seclink{4}. Put \(C_0=C_*\) and let
\[
 J_0=\int_{\prod v_i\in N-I}\prod_i\frac{dv_i}{\log v_i}
\]
over this box with its weights. For a triple, let \(w\) be the largest
factor exponent to base \(N\) and put \(v=\min(w,1-w)\). The cells
are \([0.333+0.0005i,0.333+0.0005(i+1)]\), \(0\le i<334\). In a box
whose full \(v\)-range stays more than \(8/L\) from their endpoints, use
the exponent \(d_i\) of its cell. The complete list of \(10^6d_i\) in
\appcert{} ranges from \(423337\) to \(456199\). Use \(d=0.414860\) on
the remaining triple boxes and on all quartets, and \(d=d_i\) otherwise.
With \(\lambda_{d'}=\lambda^+_{d'}(N^d,N^{d/2})\), for every fixed \(A>0\),
\begin{equation*}\tag{S}\label{eq:S}
 \left|\sum_{d'\le N^d}\lambda_{d'}
       \left(A_{d'}-\frac{J_0}{\varphi(q)\varphi(d')}\right)\right|
       \ll_{A,D}\frac{H}{\varphi(q)L^A}.
\end{equation*}
\end{proposition}

The largest sifting exponent is \(0.2280995\), so each prime \(N-y\in I\)
passes the sieve. The upper divisor polynomial is nonnegative. It
therefore suffices to cover each ordered region from the outside.
Increasing \(A\) absorbs any fixed power of \(L\) in the number of boxes.

We prove the propositions together. In \eqlink{P} the ambient size is
\(P=Y\) and we use the reference length \(P^h\) with \(h=0.999990\).
In \eqlink{S} take \(P=N\) and \(h=0.914990\).
In both cases the centre \(X\asymp P\), since \(N-I\subset[N/4,N]\)
even at \(u=1\). Subdivide \(I\) or \(N-I\) into
\(\lceil H/P^h\rceil\) equal pieces of length \(W\asymp P^h\), assigning
internal endpoints once and preserving the open ends. On the switched
sum this is possible since \(H\ge N^{0.91499085}\). Bounds with numerator
\(W\) on each piece sum to the asserted bounds with numerator \(H\).

\section{The small and intermediate conductors}\label{sec:3}

Set \(\theta=h-0.500130\) and \(f=0.000050\), so \(k\le 2P^f\).
We use \(Q\le e<2Q\) for a dyadic interval of conductors. Write \(\tau\)
for the divisor function, an overbar on a residue for its multiplicative
inverse, and \(\xi,\chi\) for Dirichlet characters. For a unit target \(A\)
and an eligible prime define
\[
 G_\ell^A(y)=1_{y=A\bmod\ell}-1_{(y,\ell)=1}/(\ell-1),\qquad G_e^A=\prod_{\ell\mid e}G_\ell^A .
\]
Take \(G_1^A=1\). Expanding the congruence by choosing the centred or
the unit term at each prime of an eligible squarefree \(d\) gives
\begin{equation}
 1_{y\equiv N\bmod d}
    =\sum_{ce=d}\frac{1_{(y,c)=1}}{\varphi(c)}G_e^N(y). \label{eq:3}
\end{equation}
Retain the signed \(\lambda_{ce}\) and the prescribed \(k\)-class. For fixed \(j\),
\(\sum_{c\le N}\mu^2(c)\tau(c)^j/\varphi(c)\ll_j L^{O_j(1)}\) by the Euler product. The
original coefficients remain bounded after summation over the possible mark. In the
small-conductor calculation we count the original primes and prime products before expanding
any prime indicator.

\subsection{The main term and the small conductors}

Choose \(J_1\) a fixed large number, specified by the required logarithmic saving. For \(e\le
L^{J_1}\) remove \(1_{(y,c)=1}\) at a cost
\[
 \ll L^{O(J_1+1)}\{(W/k)N^{-a+o(1)}+1\}
\]
for fixed \(c\), after summing these \(e\). Indeed an offending prime of \(c\) dividing \(y\)
is \(\gg N^{a-o(1)}\). Counting its multiples in the \(k\)-class costs \(W/(k\ell)+1\), since
a product of a fixed number of primes has bounded ordered multiplicity. The original prime
satisfies the same bound. Every prime factor of \(y\) exceeds \(e\). Expand \(G_e^N\) over
\(t\mid e\) as the sum of \(1_{y=N\bmod t}\mu(e/t)/\varphi(e/t)\).

Fix all but a largest prime in a switched box, and write \(A_0'\) for their product. The
variable prime has height \(V_0\asymp P/A_0'\) and reference length \(w=W/A_0'\). Here
\(V_0\ge N^{1/4-o(1)}\). For the prime sum \(A_0'=1\). The fixed primes exceed \(kt\) for
large \(N\), so all imposed classes are reduced. Endpoints and factor cutoffs can make the
resulting intersection short. For any intersection \((v_0,v_1]\) of length \(O(w)\) subtract
the two counts with common left endpoint \(v_0-w\). Each length is between \(w\) and \(O(w)\).

We enlarge the working modulus by a power of two so that its logarithm
has order \(L\), while primitive real conductors dividing it still have
polylogarithmic size. Lift \(kt\) to \(Q'=m_0kt\), where \(m_0\) is a power of two in \([N^{0.001},2N^{0.001})\).
There are exactly \(m_0\) reduced lifts because \(2\mid k\). We have \(\log Q'\asymp L,\ Q'\le
N^{0.0011}\) eventually and \(\operatorname{rad}(Q')\le 2L^{D+J_1}\). The conductor of a
primitive real character inducing a character modulo \(Q'\) has squarefree
odd part and 2-part at most 8, by the unit groups at prime powers. Its
conductor is therefore at most \(8\rad(qt)\).
Apply Siegel's bound with exponent \(1/(2(D+J_1+1))\)
\cite[(1.2)]{tz}. Any candidate real exceptional zero is at distance
\(\gg_{D,J_1}L^{-1/2}\) from 1. Since \(\log Q'\asymp L\), this exceeds
\(1/(13\log(3Q'))\) for all sufficiently large \(N\). The threshold in
this comparison may be ineffective. The candidate zero is therefore
outside the McCurley exceptional strip \cite[Introduction and proof of Lemma~4.1]{tz}, giving
the nonexceptional parameters in the next estimate.

Apply the short-interval theorem of Thorner and Zaman \cite[Theorem~2.3]{tz} at \(Q'\) with
\(\lambda=1,\ \vartheta=7/12,\ \varepsilon=0.05\). For the product of all the Dirichlet
\(L\)-functions modulo \(Q'\), (3.1) there gives zero-free width
\[
 \delta(T')\ \ge\ \frac{1}{40000\{\log\operatorname{rad}(Q')+
             (\log(Q'T'))^{3/4}(\log^+\!\log(Q'T'))^{3/4}\}}
 \gg_{D,J_1} L^{-3/4}(\log L)^{-3/4}
\]
through \(T'=N^2\), with \(\log^+v=\max(0,\log v)\) in this bound. The bound for any real zero
just given suffices on the same range. For a height \(x_0\asymp V_0\) and one of the
comparison lengths \(h'\asymp w\), the theorem requires \(4\le h'\le x_0\) and
\(h'/\varphi(Q')\ge x_0^{\vartheta+\varepsilon}\). The first inequalities hold eventually. On
products the exponent surplus in units of \(\log N\) is at least
\[
 (5/12-0.05)/4-(1-0.914990)-0.0011-o(1)=1667/300000-o(1).
\]
On primes \(w\asymp Y^{0.999990}\) and \(V_0\asymp Y\), giving more surplus. The relative
error in the weighted prime count is bounded by a constant times
\[
 \sqrt{x_0/h'}\,\frac{\log x_0}{\log Q'}
 \sup_{{\rm e}x_0/h'\le t'\le x_0^{(1-\vartheta)(1-\varepsilon)}/Q'}
      x_0^{-\varepsilon^2\delta(t')}/\sqrt{t'}+x_0^{-\varepsilon\vartheta/2}.
\]
Thus it is \(O_{A,D,J_1}(L^{-A})\) for every fixed \(A\). The supremum ordinates are below
\(N^2\), and its lower endpoint controls the square-root factor. This invokes the zero-free
region for every primitive conductor dividing the lift, including conductor one.
Since \(\varphi(Q')=m_0\varphi(q)\varphi(t)\), summing the \(m_0\) lifts
gives the density \(1/(\varphi(q)\varphi(t))\). Subtraction and partial
summation give the prime measure \(dv/(\varphi(q)\varphi(t)\log v)\)
on the intersection with absolute error
\(O_A(w/(\varphi(q)\varphi(t)L^A))\), also with bounded weights of polylogarithmic variation
by increasing the accuracy.

Summing \(1/A_0'\) over the frozen tuple costs at most a log power. For the remaining main
term put \(y=A_0'v\). The last density becomes \(dy/(A_0'\log(y/A_0'))\). At fixed \(y\) and
the other coordinates, each frozen prime on a dyad \([U,2U]\) now carries a reciprocal weight
whose supremum plus total variation is \(O(L^C/U)\), times the reciprocal factors of the other
primes. The ordinary prime theorem, for example Thorner and Zaman \cite[Theorem~1.1]{tz} at
modulus 2, has cumulative error on a dyad \(O_E(U/L^E)\) for every fixed \(E\), uniformly to
any endpoint. Partial summation replaces each frozen prime by its continuous measure. Summing
reciprocal factors and integrating \(y\) over \(O(W)\) gives \(J_0/(\varphi(q)\varphi(t))\) to
the required precision. After multiplication by the coefficients of \(G_e\), the principal
parts for \(e>1\) cancel because \(\varphi(t)\varphi(e/t)=\varphi(e)\) and \(\sum_{t\mid
e}\mu(e/t)=0\). At \(e=1\), \(c=d\), the cofactor weight in \eqlink{3} produces precisely
\(J_0/(\varphi(q)\varphi(d))\).

\subsection{A hybrid large sieve on a fixed progression}

For \(L^{J_1}<e\le P^\theta\) group \(e\) into dyadic intervals
\(e\asymp Q\). The primitive character expansion
\[
 G_e^N(y)=\frac{1}{\varphi(e)}\sum_{\chi\bmod e}^{*}\overline{\chi(N)}\chi(y)
\]
follows from orthogonality with the principal character removed at each prime.
The star restricts the sum to primitive characters. The identity holds on
nonunits as well. Expand the unit class at \(k\) by all characters \(\xi\bmod k\), with
coefficient \(1/\varphi(q)\). For coefficients \(b_n\) on an interval of \(U\) consecutive
integers we claim
\begin{equation}
 \sum_{\substack{e\asymp Q\\(e,k)=1}}\ \sum_{\chi\bmod e}^{*}\sum_{\xi\bmod k}
 \left|\sum_n b_n\chi(n)\xi(n)\right|^2
 \ll (U+kQ^2)\sum_n|b_n|^2. \label{eq:4}
\end{equation}
Orthogonality at \(k\) gives \(\varphi(k)\) times the sum over reduced \(b_0\bmod k\) of
separate squares on \(n=b_0+kj\). At \(e\), expand each primitive character by its Gauss sum
of absolute value \(\sqrt e\), then extend the resulting character square to all characters
for an upper bound. This gives at most \(\varphi(e)/e\) times the sum over reduced \(v\bmod
e\) of squared additive transforms at \(kv/e\) on the \(j\)-interval. The factor from \(b_0\)
has unit absolute value. Modulo one these fractions are distinct, separated by \(1/(4Q^2)\).
Apply the additive large sieve \cite[Theorem~1]{mv} to the \(j\)-interval of length
\(O(1+U/k)\), sum its coefficient norms over \(b_0\), and use \(\varphi(k)\le k\). This proves
\eqlink{4}.

For a dyad \(n\asymp U\), inserting \(n^{-it'}\) and integrating over \(|t'|\le Z'\),
\(Z'\ge1\), replaces the right-hand factor in \eqlink{4} by \(O(U+kQ^2Z')\). Indeed an
indicator of log-width \(c/Z'\) has transform \(\gg1/Z'\) on these heights with \(c\) small.
Plancherel bounds the moment by \(O((Z')^2)\) times the integral of the corresponding short
squares in log position. Their lengths on the original integer axis are \(O(1+U/Z')\), and
each coefficient occurs for log-length \(O(1/Z')\). This proves the hybrid form for every
allowed \(k\).

For two physical groups of sizes \(U_1U_2\asymp P\), restrictions at the omitted \(c\) split
on their coefficients. On the line of real part one each group has squared coefficient norm
\(\ll L^C/U_i\). For example \(\tau_r^2\le\tau_{r^2}\) and \(\sum_{n\le y}\tau_j(n)\le
y(1+\log y)^{j-1}\) for fixed \(r,j\). The difference of the Perron kernels for an interval of
length \(O(W)\) is \(O(W\min(1,T/Z'))\) on a dyadic height \(Z'\), \(T=P/W\). One can use
half-integer endpoints and truncate at \(P^{10}\). The nearest integer is at least a half-unit
away, so the truncated Perron error for terms of size \(P^{o(1)}\) on a product dyad is
\(O(P^{-7+o(1)})\) per character before summation, sufficient throughout these ranges. Smooth
windows follow by partial summation. After \(1/\varphi(e)\ll L/Q\) and Cauchy on the two
groups, division by \(W/\varphi(q)\) bounds a band by
\[
 \frac{L^C}{Q}\min(1,T/Z')\prod_{i=1}^2(1+kQ^2Z'/U_i)^{1/2}.
\]
Summing the height bands gives, up to a fixed log power,
\begin{equation}
 Q^{-1}+\sqrt{kT/\min(U_1,U_2)}+kQT/\sqrt P. \label{eq:5}
\end{equation}
The absolute values used in this mean absorb \(\lambda_{ce}\) at fixed \(c\). We have
\(f+\theta+1-h=0.499920<1/2\) for both sequences.

\paragraph{Application to the two sequences.}

For a switched triple or quartet group a largest prime against the remaining factors. The largest exponent
is at least \(0.25-o(1)\) by the number of factors. The complement contains an unmarked prime
of exponent at least \(b-o(1)\). This exceeds \(f+1-h=0.085060\), so \eqlink{5} suffices. For
the initial prime sum use Vaughan's identity \cite[Chapter~3]{vaughan} with
\(U_0=V_1=P^{0.14}\), in the form
\[
 \Lambda=\Lambda_{\le U_0}+\mu_{\le V_1}*\log
 -\Lambda_{\le U_0}*\mu_{\le V_1}*{\bf1}
 +\Lambda_{>U_0}*\mu_{>V_1}*{\bf1}.
\]
The first term misses the dyad. Group the two short factors together, of size at most
\(P^{0.28}\). If this grouped variable exceeds \(P^{0.14}\), it and its complement satisfy
\eqlink{5}. Each group in the last convolution, with one long factor on each side, has size at
least \(P^{0.14-o(1)}\). For the remaining short sums fix the small variable and retain its
required class on the free or logarithmic variable modulo \(k\). On that class \(n=b_0+kj\)
the primitive \(\chi(n)\) is a unit multiple of \(\chi(j+b_0\overline k)\bmod e\). Its
interval sum is \(O(\sqrt e\log(2e))\) by Gauss expansion, zero at frequency zero and a
geometric-sum bound at the other frequencies. Partial summation allows the logarithm. Expand
the cofactor unit on this variable by Möbius divisors of \(c\). These divisors are coprime to
\(ke\), and their cost \(\tau(c)\) is summable with \(1/\varphi(c)\). The total short-sum cost
before normalization is \(\ll P^{0.14}Q^{3/2}L^C\tau(c)\). Indeed the \(\varphi(e)\) character
count cancels its inverse and \(\sum_{e\asymp Q}\sqrt e\ll Q^{3/2}\). Here
\(0.14+3(0.499860)/2+0.000050=0.889840<0.999990\). Divide \(\Lambda\) by \(\log y\) and remove
proper powers as justified in \seclink{4}.

The remaining log powers arise from a fixed number of dyadic variables, individual box weights and
cofactor divisor moments. Choose \(J_1\) large enough to absorb these powers and the requested
savings in \eqlink{5}. Then request sufficiently high accuracy in the small-conductor argument
to absorb its fixed \(L^{O(J_1+1)}\) costs. This proves the low-conductor portions of
\eqlink{P} and \eqlink{S}, including every term on the quartet and boundary rows at level
\(P^{0.414860}\).

\section{Factorization of the moduli and the sequence}\label{sec:4}

On a switched sector use a nonnegative smooth partition of unity in each \(\log p_i\), with
bounded overlap and widths \(O(L^{-2})\), for instance translates of a fixed smooth bump
divided by their positive sum. Keep every box whose support meets the ordered sector. The
weights of all boxes covering a selected tuple sum to one. Inside a box the
labelled prime variables range independently. This may include tuples
with a different ordering or repeated factors. The upper sieve polynomial
is nonnegative, so these extra tuples preserve the upper bound. The
number of boxes is a fixed power of \(L\). On a triple box take the full range of
\(\min(w,1-w)\) over its support, with \(w\) the log-base-\(N\) exponent of the largest
factor. Give the box the ordinary level if this range comes within \(8/L\) of any of the 335
endpoints \(0.333+0.0005i,\ 0\le i\le334\). In the other boxes the cell is unambiguous. The
true complementary exponent differs from \(1-w\) by at most \((\log4+o(1))/L\), since \(N/4\le
y\le N\) before smoothing. Moving the second group to a representative dyadic length adds at
most \((\log2+o(1))/L\). Both changes fit within the assigned boundary layer. The enlarged
boundaries for ordering, marks and the finitely many changes of split have vanishing measure
on the limiting exponent simplex. All prime exponents there are bounded away from zero, so the
total added model cost tends to zero in the normalization of \eqlink{1}.

Smooth the total window within \(W/L^{C_2}\) of each endpoint. At an eligible
modulus \(d\) there are \(O(W/(kdL^{C_2})+1)\) integers in these strips
satisfying both congruences, and any product of the given primes has bounded
multiplicity. Up to level \(P^{d_0}\), summing the absolute divisor
coefficients costs \(O((W/k)L^{C-C_2}+P^{d_0+o(1)})\). This estimate
applies before expanding \eqlink{3}. Choose \(C_2\) for the required
logarithmic saving. One can take an inner cutoff for \(S\) and outer
cutoffs for all terms subtracted in \eqlink{2}. Derivatives of the dyadic
factor cutoffs on their logarithmic scales are bounded by fixed powers of
\(L\). The window cutoff has \(j\)-th derivative \(O_j((L^{C_2}/W)^j)\).

At \(e>P^\theta\), keep \(G_e^N\) intact until the physical split is chosen. On the switched
triple take the largest original prime against the product of the other two, designating the
shorter group as the second variable. A change from \(\log_N y\) to 1 costs \(O(1/L)\)
uniformly. For zero marks the largest exponent is at most \(1-2b=0.433\). For one mark it is
at most \(1-a-b=0.6235\). In both cases \(v=\min(w,1-w)\in[1/3,1/2]\) in the limit. Factor
weights on each group are arbitrary divisor-bounded coefficients. The quartets and all
boundary boxes have already been treated in \seclink{3}.

\subsection{The large-conductor terms on primes}

In the prime sum replace the prime indicator by \(\Lambda(y)/\log y\). Proper powers
contribute \(O(P^{1/2+o(1)})\) over the signed error sum even after absolute values in
\eqlink{3}. For each \(y\) in the window, \(0<N-y\le N\le P^{200/183}\). Expanding \(|G_e^N|\) confines the
retained divisors to \(N-y\) with divisor multiplicity and gives reciprocal totients on the
other factors. Their sum for fixed \(y\) is \(P^{o(1)}\), and there are \(O(P^{1/2}\log P)\) prime
powers of higher degree. The same argument applies to the Vaughan decomposition in
\seclink{3}.

Heath-Brown's finite identity \cite[Lemma~1]{hb} of order 10 at \(X_0=(3P)^{1/10}\) writes the
relevant coefficients of \(\Lambda\) as
\[
 \sum_{j=1}^{10}(-1)^{j-1}\binom{10}{j}
      \mu_{\le X_0}^{*j}*{\bf1}^{*(j-1)}*\log .
\]
Indeed \(({\bf1}_{\{1\}}-\mu_{\le X_0}*{\bf1})^{*10}\) is supported above \(X_0^{10}\). Each
Möbius slot has exponent at most \(0.1+o(1)\), and the others are free or logarithmic. Keep
the physical piece cutoff on \(mn\) throughout the two-group estimate. On a smooth dyad
separate any dyadic parent cutoff and \(1/\log y\) by Mellin inversion in the product of its
slots. These dyadic factors have bounded or polylogarithmic derivatives in the scaled
variable, and their Mellin \(L^1\) cost is a log power. Integrating by parts to a fixed
sufficiently high order truncates at \(|t|\le P^\eta\) to any required power for each fixed
\(\eta>0\). A free slot with twist \(n^{it}\) has order-\(j\) derivative in its scaled
variable \(O_j(P^{O_j(\eta)})\). An arbitrary grouped coefficient remains divisor bounded. The
dyads of a product of at most 20 slots fit a bounded number of group dyads.

Normalize the slot exponents to sum to one, changing each dyadic exponent by \(O(1/L)\). Among
all partitions choose one maximizing the smaller sum \(v\). When \(v\ge 0.379\) take the
corresponding arbitrary split. Otherwise each positive slot on the heavier side is at least
\(1-2v\), since moving a smaller slot would increase the minimum. That side has at most two
such slots because \(3(1-2v)>1-v\). One has exponent at least \((1-0.379)/2=0.3105\) and is
free. For its exponent between 0.3105 and 0.379, use a smooth second variable. Between 0.379
and 0.5 use it as an arbitrary second variable. Between 0.5 and 0.54 take its complement, of
exponent at least 0.46. If the free slot exceeds 0.54 sum over it directly. For a fixed
complementary tuple and original modulus, keep the single prescribed class at \(k\). At every
retained prime use the target class minus its omitted-unit term. Expand each remaining unit
exclusion by \(1_{(v,c)=1}=\sum_{d\mid(v,c)}\mu(d)\). CRT gives a sum of individual residue
conditions on the free variable of total absolute coefficient at most a fixed divisor
function, hence \(P^{o(1)}\). The complete mean is zero at a retained prime of \(e\), unless a
nonunit complementary factor already makes the summand zero. The piece cutoff on the free
variable has polylogarithmic total variation, even on the short physical interval. Its Mellin
twist increases that variation by \(P^{O(\eta)}\). Counting a single residue class to
discrepancy \(O(1)\) and applying partial summation therefore costs \(P^{O(\eta)+o(1)}\) after
its length term. Summation over the \(P^{1-0.54+o(1)}\) complementary tuples and the moduli
costs \(O_\epsilon(P^{1-0.54+0.513+\epsilon})\). Here \(0.973 < h-f=0.999940\). This finishes
the long free-slot case. The other prime splits are covered with six millionths of padding on
either side of the 0.379 transition and below 0.3105.

\subsection{Factorizing the full modulus}

Iwaniec's well-factorability theorem for the linear-sieve remainder
\cite[Theorem~1]{iwerror} motivates the following use of the Rosser
support. We prove the factorization needed here from the cubic tests,
including the prescribed mark. After assigning each modulus to two
factors we keep its coefficient as a joint function of that pair.

For each split of the sequence, \seclink{6} gives capacities \(P^\rho,P^\sigma\)
with \(\rho+\sigma=d_0\). Here \(d_0=0.513\) in the prime sum and \(d_0=d_i\)
on an interior triple in its \(i\)-th cell. For the decreasing sieve primes the upper
cubic conditions in \seclink{1} imply \(p_1\cdots p_{i-1}p_i^2\le P^{d_0}\) at all indices, by
the current odd cubic test or its immediate predecessor and \(p_i\le p_{i-1}\). The lower
cubic tests work from the second index, and at the first \(p_1^2<N^{2a}\le Z\). Place each
prime into a factor whose capacity permits it, choosing the first if both
do. If the current factors are \(D_1,D_2\), failure would imply
\((D_1p_i)(D_2p_i)>P^{\rho+\sigma}\), contradicting the square test
for the current prefix. For a marked term first place its
prescribed mark into a cap of exponent at least 0.310 in units of \(Y\). This fits since
\(b/0.915<0.310\). The residual product capacity is at least \(Z/m\), the residual upper
level. The same square test packs all its divisors. If \(Z<Y^{0.513}\) keep the full certified
caps. The smaller polynomial's support obeys the same packing tests.

Restrict the assignment of prime factors of \(d\) to the conductor \(e=e_1s\).
Since \(e>P^\theta\), it gives \(e_1\le P^\rho\) and
\(P^{\theta-\rho}<s\le P^\sigma\). Next expand \(G_{e_1}^N\). A choice
of \(c'\mid e_1\) leaves the target class at \(r=e_1/c'\) and the unit
condition at \(c'\), with coefficient \(\mu(c')/\varphi(c')\).
For fixed \(c,c'\) the full modulus is \(cc'rs\). Its choices of mark
give a bounded joint weight \(\lambda_{r,s}\). Even at \(r=1\), the
lower bound on \(s\) still follows from \(e\).

Write \(m,n\) for the two grouped variables. From this point the mark is
part of the modulus weight. The congruences are \(mn\equiv C_0\pmod{k}\)
and \(mn\equiv N\pmod r\), with \(G_s^N(mn)\) still present. The unit
condition at \(cc'\) splits between the two coefficients.

For a smooth slot \(n\), insert \(\sum_{d_1\mid(n,cc')}\mu(d_1)\). Every \(d_1\) is coprime to
\(krs\). For \(d_1>P^{10^{-9}}\), expand \(|G_s^N|\) into divisors \(s'\mid s\). Multiples of
\(d_1\) in the class modulo \(krs'\), including product multiplicity, cost
\[
 \ll_\epsilon \frac{P^\epsilon}{\varphi(s/s')}
                    \left(\frac{W}{krs'd_1}+1\right).
\]
The length terms have harmonic sums in \(r,s',s/s'\) and reciprocal cofactors in \(c,c'\),
leaving the saving \(P^{-10^{-9}}\) up to \(P^\epsilon\). For the endpoint, \(cc'rs\le
P^{d_0}\) gives \(O_\epsilon(P^{d_0+\epsilon})\) tuples including divisor choices. This is
negligible for both sequences.

For \(d_1\le P^{10^{-9}}\) write \(n=d_1n'\). With the original \(C_0=C\) on primes and
\(C_0=C_*\) on products, set
\begin{equation}
 C_1=C_0\overline{d_1}\pmod k,\qquad
 A_1=N\overline{d_1}\pmod{rs},\qquad
 G_s^N(d_1mn')=G_s^{A_1}(mn'). \label{eq:6}
\end{equation}
These equalities follow by multiplication by \(d_1^{-1}\) in the two
residue rings. The centre, window length and size of the second group
become \((X,W,V)/d_1\). Thus the unsquared sum is normalized by
\(W/(kd_1)\). The unit condition on the first group remains in its
coefficient. As an example of the change of class, take \(N=1000\),
\(k=18\), \(C=11\), \(r=13\), \(s=11\), and \(d_1=7\). The classes
\(11,17\bmod18\) for the prime and product sequences become
\(17,5\bmod18\), while \(A_1=102\bmod143\) in both cases.
At \(d_1=1\) we recover \(C_1=C_0,\ A_1=N\). The number of small divisors
\(d_1\mid cc'\), summed with \((\varphi(c)\varphi(c'))^{-1}\), costs a log power by the Euler
product in \seclink{3}. We choose the ensuing exponent losses below \(10^{-10}\) after fixing
the cutoff and the margins of \seclink{6}.

\section{A dispersion estimate for signed bilinear sums}\label{sec:5}

Write \(X,W',V\) for the actual centre, length and second group size after \eqlink{6}. Before
any division \(W'=W\). Let \(UV\asymp X\), \(r\asymp R,\ s\asymp S_0\) on dyads, with \(S_0\)
denoting the terminal modulus size. Write \(b_r\) for the simultaneous class \(C_1\bmod k,\
A_1\bmod r\). With \(G_s=G_s^{A_1}\) set
\begin{equation}
 \begin{split}
 {\cal E}&=\sum_{r,s}\lambda_{r,s}\sum_{m,n}\alpha_m\beta_n w(mn)
                 1_{mn=b_r\bmod kr}G_s(mn),\\
 K&=\frac{W'V}{XkR},\qquad Z_1=\frac{kRS_0^2 V}{W'},\qquad
 J=\frac Vk,\qquad T=\frac{X}{W'} .
 \end{split} \label{eq:7}
\end{equation}
Here \(r,s\) are odd and squarefree with \((r,s)=(rs,kN)=1\). The target
at their primes is the common rational number \(N/d_1\), reduced in the
corresponding unit groups. Take \(d_1=1\) when no variable was divided.
The coefficients are bounded by fixed divisor functions and logarithmic
powers. The weight \(w\) localizes the product to \(|mn-X|\ll W'\), with
derivatives on the window scale as in \seclink{4}. In the smooth case
\(\beta_n\) has the derivative bounds there, including the possible
Mellin twist. Dividing by \(d_1\) divides \(K\) and \(J\) by \(d_1\)
and preserves \(Z_1\) and \(T\), as follows directly from \eqlink{7}.

\begin{proposition}[Dispersion on one dyadic piece]\label{prop:disp}
Suppose \(K,S_0,J/S_0,W'/(kRS_0^2)\) each exceed a fixed positive power
of \(P\). Fix \(\epsilon>0\) and choose the auxiliary truncation exponents
in the smooth weights sufficiently small in terms of \(\epsilon\).
For direct completion let \(m_1=1\) or 2, the number of
terminal factors that vary together. For the translated estimates take
\(m_1=1\). Let \(\mathcal B\ge1\) be the number parameter for frequency
intervals and \(A\ge2\) the translate length. Put
\[
 B_m=(Z_1\mathcal B/S_0^m)^{1/2},\qquad
 U_\nu(D,x)=D^{-\nu/2}
       +\left(\frac{\sqrt D}{J}\right)^\nu (1+x)^{\nu/2}.
\]
For each of the following choices,
\begin{equation}\label{eq:8}
 \frac{|\mathcal E|^2}{(W'/k)^2}
 \ll_\epsilon P^\epsilon \bigl(K^{-1}+S_0^{-1}+E_{\rm off}\bigr).
\end{equation}
For direct completion take \(D_b=RS_0^{2+m_1}\) and
\[
 E_{\rm off}=B_{m_1}+Z_1 U_{1/2}(D_b,T/\mathcal B).
\]
For arbitrary coefficients one may translate the outer factor or the
moving factors. The pairs \((P_0,D_b)\) are respectively
\((R,S_0^3)\) and \((S_0^2,RS_0)\), and in both cases take
\[
 E_{\rm off}=B_1+Z_1\bigl(A^{-1/4}
             +U_{1/4}(D_b,TP_0A/(\mathcal B J))\bigr).
\]
For a smooth second coefficient take \((P_0,D_b)=(S_0,RS_0)\) and
\[
 E_{\rm off}=Z_1\bigl(A^{-1/2}+U_{1/2}(D_b,TP_0A/J)\bigr).
\]
Each translated estimate requires \(P_0A\ll J\). All constants may
depend on the fixed divisor and smoothness bounds. The joint coefficient
\(\lambda_{r,s}\) may depend on both moduli.
\end{proposition}

\subsection{The first square and its two diagonals}\label{disp:diagonals}

We prove Proposition~\ref{prop:disp}. In this proof write
\[
 H_*=W',\quad S=S_0,\quad Z=Z_1,\quad B=\mathcal B,\quad
 \nu=m_1,\quad \xi=A_1,\quad W_0=kr .
\]
Thus \(B\) counts frequency intervals up to a constant factor and \(\nu\)
counts the moving terminals. Write \(e(t)=\exp(2\pi i t)\) and
\(e_d(t)=e(t/d)\). The rational number \(\xi\) is a unit at every
odd sieve prime in the moduli. At a prime \(p\) the local factor is
\[
 G_p(y)=1_{y=\xi\bmod p}-1_{p\nmid y}/(p-1),\qquad G_s=\prod_{p\mid s}G_p .
\]
We use \(\ll_\epsilon P^\epsilon\) for fixed divisor powers, log powers and smooth truncation
losses. Only finitely many such factors occur. Given the final \(\epsilon\), choose the individual
divisor exponents and the Fourier and Mellin cutoffs small enough for their sum. All scales in a
nonempty sum are \(P^{O(1)}\).

For fixed \(r\) let \(D_m=\sum_{s,n}\lambda_{r,s}\beta_n w(mn)1_{mn=b_r\bmod W_0}G_s(mn)\). Cauchy
first in \(r\) and then in \(m\) gives
\[
 |{\cal E}|^2\ll_\epsilon RU P^\epsilon
             \sum_{r\asymp R}\sum_m \psi(m/U)|D_m|^2 .
\]
Here \(\psi\ge0\) is a smooth compact dyadic majorant equal to one on the original \(m\)-support.
This uses \(\sum_{m\asymp U}|\alpha_m|^2\ll_\epsilon U P^\epsilon\). There is just one \(r\) in each
square. In its expansion the two coefficients are \(\lambda_{r,s_1}\overline{\lambda_{r,s_2}}\).
Their arguments in \(s\) need no factorization.

Since \(b_r\) is a unit, both congruences imply \((n,W_0)=1\), \(n'=n+W_0 l\), \(m=b_r\bar n\bmod
W_0\). Conversely these conditions give both congruences. From \(|m(n'-n)|\ll H_*\) and \(m\asymp
U\asymp X/V\) we get \(|l|\ll K\). Insert smooth functions of \(n/V,n'/V\) equal to one on the
supports, so both variables stay on positive dyads in later integrations.

\emph{At \(l=0\)} the two \(\beta\)'s yield \(|\beta_n|^2\). At each \(y=mn\) the square of the sum
over \(s\) is nonnegative. Bound its outside weight, summed over the factorizations of \(y\), by
\(O_\epsilon(P^\epsilon)\). The remaining upper bound is a constant times
\[
 P^\epsilon\!\!\!\sum_{\substack{|y-X|\ll H_*\\y=b_r\bmod W_0}}
                  \left|\sum_s\lambda_{r,s}G_s(y)\right|^2 .
\]
For each pair \(s_1,s_2\), expand the point masses and \(1_{p\nmid y}=1-1_{p\mid y}\) prime by
prime. Each resulting progression is coprime in modulus to \(W_0\), or empty by incompatibility. Its
count differs from length times its density by \(O(1)\), and the sum of absolute coefficients is
\(O(1)^{\omega(s_1s_2)}\). The mean at a prime unique to one terminal is zero. On an equal pair the
local mean of \(G_p^2\) is \((p-2)/(p(p-1))\le1/p\). Thus the means cost \(\ll_\epsilon P^\epsilon
H_*/W_0\), since \(\sum_{s\asymp S}1/s\ll1\). All endpoint errors cost \(\ll_\epsilon P^\epsilon
S^2\), absorbed by \(H_*/W_0\) by the fourth domain assumption.

\emph{At \(s_1=s_2=s,\ l\ne0\)} majorize each factor by \(\sum_{d\mid s}1_{y=\xi\bmod
d}/\varphi(s/d)\). For a fixed \(m\) contributing to the original sum we have \((m,W_0s)=1\). The
absolute single \(n\)-sum in its \(W_0\)-class and physical window is
\[
 \ll \sum_{d\mid s}\frac{1+H_*/(m W_0d)}{\varphi(s/d)}
 \ll_\epsilon P^\epsilon(1+K/S).
\]
Summing that same single sum over \(m\) by \(y=mn\) costs
\(\ll_\epsilon P^\epsilon(1+H_*/(W_0s))\) for this \(s\). These two bounds control the double
\(n,n'\)-sum by the supremum of one factor times the total mass of the other. Summation over \(s\)
gives \(\ll_\epsilon P^\epsilon(H_*/W_0)(1+K/S)\), since \(H_*/W_0\gg S^2\). Including \(l=0\) in
this positive majorant only enlarges it. Multiplying the diagonal bounds by \(RU\), summing \(O(R)\)
outer moduli, and dividing by \((H_*/k)^2\) costs \(\ll_\epsilon P^\epsilon(K^{-1}+S^{-1})\), since
\(kRU/H_*\asymp K^{-1}\).

\subsection{Poisson summation at two different terminals}\label{disp:poisson}

Fix \(r\) and \(l\ne0\), and write \(c=(s_1,s_2),\ s_1=ca_1,\ s_2=ca_2,\ W=S/c\). Squarefreeness
gives pairwise coprimality of \(c,a_1,a_2\), also coprime to \(kr\). The unequal terminals ensure
\(a_1a_2>1\). Each \(a_i\asymp W\). Put \(D'=W_0 c a_1a_2\), and write \(w(y)=\omega((y-X)/H_*)\).
For fixed \(n,n'=n+W_0l\) use Poisson on each residue modulo \(D'\). The finite Fourier transform
has the positive character \(e_{D'}(jt)\). Its continuous partner is \(D'^{-1}\int
f(m)e(-jm/D')\,dm\). Substituting \(m=(X+H_*t)/n\) gives exactly
\[
 \frac{H_*}{nD'}\, e\!\left(-\frac{jX}{nD'}\right)
 \int\psi\!\left(\frac{X+H_*t}{nU}\right)\omega(t)
 \overline{\omega\!\left(t+(X/H_*+t)W_0l/n\right)}
                 e\!\left(-\frac{jH_*t}{nD'}\right)\,dt .
\]
The prefactor \(H_*/(nD')\asymp c/Z\). Divide it by \(c/Z\) and include the resulting bounded smooth
ratio and both dyadic cutoffs in an amplitude \(A_\gamma(n)\), where the record is
\(\gamma=(a_1,a_2,j)\). Thus the continuous factor is
\begin{equation}\label{eq:9}
 (c/Z)e(-jX/(nD')) A_\gamma(n),\qquad
       0<|j|\le B_0=(Z/c)P^\eta .
\end{equation}
Here the zero frequency will vanish. On the support \((X/H_*)|W_0l|/V\ll1\), so differentiating
either window in \(n/V\) has only log-power cost. Integration by parts \(d\) times in \(t\) bounds
the untruncated integral by \(\ll_d(\log P)^{O_d(1)}(1+|j|c/Z)^{-d}\). Summing its tail and the
polynomially many original records and sites gives \(O(P^{-C})\) for any prescribed \(C\) by
choosing \(d\) after \(\eta\). On retained records, \(i\) derivatives in \(n/V\) cost
\(P^{O_i(\eta)}(\log P)^{O_i(1)}\), from \(|j|H_*/(nD')\ll P^\eta\). If \(B_0<1\) the retained sum
is empty.

For example, for two Gaussian windows
\(\omega(t)=\exp(-\pi t^2)\) and \(\psi=1\), write
\(C=n^2+n'^2\) and \(m_*=X(n+n')/C\).
Completing the square in \(m\) gives the integral divided by \(D'\) as
\[
 \frac{H_*}{D'\sqrt C}
 \exp\!\left(-\frac{\pi X^2(n-n')^2}{C H_*^2}
             -\frac{\pi H_*^2j^2}{C D'^2}\right)e(-j m_*/D').
\]
Extracting the phase in \eqlink{9} leaves \(e(-j(m_*-X/n)/D')\) in the amplitude.

Here is the finite factor before normalization. On a complete \(m\)-period write it as
\[
 \sum_{z\bmod D'}1_{z=b_r\bar n\bmod W_0}\,
 G_{s_1}(zn)G_{s_2}(zn')e_{D'}(jz),\qquad(n,W_0)=1.
\]
The Chinese remainder theorem splits its additive character at each prime \(p\mid ca_1a_2\) with
multiplier \(j\overline{D'/p}\bmod p\). At \(W_0\) the prescribed class contributes
\(e_{W_0}(jb_r\overline{nc a_1a_2})\). At \(p\) unique to \(a_i\), write \(n_i=n,n'\) respectively.
A nonunit \(n_i\) makes \(G_p(zn_i)\) identically zero. For a unit, summing
\(1_{z=\xi/n_i}-1_{z\ne0}/(p-1)\) gives zero for \(p\mid j\). For \(p\nmid j\) it gives
\[
 e_p(j\xi\,\overline{n_i(D'/p)})+1/(p-1).
\]
In particular \(j=0\) vanishes for unequal terminals. At \(p\mid c\) a nonunit in either slot again
gives zero. On two units let \(u_i=\xi/n_i\bmod p\) and \(t_p=j\overline{D'/p}\). Expansion gives
the exact sum
\[
 1_{u_1=u_2}e_p(t_pu_1)
 -\frac{e_p(t_pu_1)+e_p(t_pu_2)}{p-1}
 +\frac{\sum_{z\ne0}e_p(t_pz)}{(p-1)^2}.
\]
Since \(p\nmid W_0\), the equality of roots is equivalent to \(p\mid l\). This costs \(O(1)\) in
that case and \(O(1/p)\) otherwise, including \(p\mid j\). The product at \(c\) has modulus
\(\ll_\epsilon P^\epsilon(c,l)/c\).

Write \(n=n_0+kc\,t\) on each class modulo \(kc\). Its length is \(O(J_c)\), \(J_c=V/(kc)=J/c\gg1\),
since \(c\ll S\) and \(J/S\) has a fixed power surplus. Classes containing a nonunit at \(k\)
vanish. The \(k\)-part of the \(W_0\) factor and all factors at \(c\) are constant in \(t\) at fixed
record. Extract \((c,l)/c\), leaving these complex factors and
\(\lambda_{r,ca_1}\overline{\lambda_{r,ca_2}}\) as a scalar of modulus \(\ll_\epsilon P^\epsilon\).
Let \(F_\gamma(t)\) be the remaining periodic product over \(ra_1a_2\), with its unit indicators. It
has supremum \(\ll_\epsilon P^\epsilon\). At every one of its primes the map \(t\mapsto n_0+kc\,t\)
is invertible. The amplitude and the unnormalized exponential in the physical variable still depend
on the record.

\subsection{The second Cauchy inequality and its determinant count}\label{disp:determinant}

Fix \(r,l,c,n_0\). Choose \(\nu=1\) or \(2\). For \(\nu=1\), also fix \(a_2=b_f\) and let
\(\Pi=a_1\) move. For \(\nu=2\) put \(b_f=1,\ \Pi=a_1a_2\), allowing both ordered factors to move.
Then \(D'=W_0c b_f\Pi\). Put \(D_*=B_0 W^\nu\). The family has at most \(O_\epsilon(P^\epsilon
D_*)\) records. This is an upper reference mass and applies to arbitrary subsets with zero
coefficients. Let \(B\ge1\) denote the bin parameter in this proof. All signed \(j/\Pi\) lie in an
interval of length \(O(B_0/W^\nu)\). Subdivide it into \(O(B)\) intervals of width at most \(C
B_0/(BW^\nu)\), assigning endpoints once.

Write \(h_\gamma\) for the bounded scalar above and
\[
 z_\gamma(t)=h_\gamma F_\gamma(t) A_\gamma(n)
                 e\!\left(-\frac{Xj}{W_0c b_f\Pi n}\right),\qquad
 S_h(t)=\sum_{\gamma:\, j/\Pi\ \mathrm{in\ bin}\ h}z_\gamma(t).
\]
Let \(w_0\) be a smooth majorant of the dyad in \(n\). For the arbitrary physical coefficient, the
square of the normalized sum is at most
\[
 \begin{split}
 \left|\frac{\sum_t\beta_n\overline{\beta_{n'}}\sum_h S_h(t)}
                  {J_cD_*}\right|^2
 &\ll_\epsilon P^\epsilon\frac{B}{J_cD_*^2}\sum_t w_0(n)\sum_h |S_h(t)|^2\\
 &\ll_\epsilon P^\epsilon\frac{B}{D_*^2}
       \sum_{\gamma,\gamma'\ \mathrm{in\ same\ bin}} |I_{\gamma,\gamma'}|.
 \end{split}
\]
The first inequality uses \(\sum_{t:\,n\asymp V}|\beta_n\overline{\beta_{n'}}|^2\ll_\epsilon
J_cP^\epsilon\) and \(|\sum_h S_h|^2\le O(B)\sum_h|S_h|^2\). In the second, expand the square,
remove the scalar factors, and set
\[
 I_{\gamma,\gamma'}=\frac1{J_c}\sum_t F_\gamma(t)\overline{F_{\gamma'}(t)}
              W_{\gamma,\gamma'}(t)e(\alpha/n),\qquad
 \alpha=-\frac{X}{W_0c b_f}\left(\frac j\Pi-\frac{i}{\Pi'}\right).
\]
The new weight is \(w_0 A_\gamma\overline{A_{\gamma'}}\), with the same scaled derivative bounds. In
particular all translates taken below act on smooth archimedean factors and finite periodic
functions. The same-bin restriction gives
\[
 |\alpha|/V\ll \frac{XB_0}{BW_0c\,b_f W^\nu V}
       \ll TP^\eta/B,
\]
since \(b_f W^\nu\asymp W^2,\ W_0c W^2\asymp kRS^2/c\). A single record without binning has
\(|Xj/(D'V)|\ll TP^\eta\). This distinction accounts for the physical length \(H_*\) in the curved
phase.

Write \(g=(\Pi,\Pi'),\ \Delta=j\Pi'-i\Pi\). The two signed integers \(j\Pi',i\Pi\) are nonzero, of
size \(O(D_*)\). At \(\Delta=0\), choose their common signed value, then factor it in both ways.
Each factorization, including splitting either \(\Pi\) into two labeled terminals, has
\(O_\epsilon(P^\epsilon)\) choices, so there are \(O_\epsilon(P^\epsilon D_*)\) ordered pairs. The
bound \(|I|\ll_\epsilon P^\epsilon\) gives a cost \(O_\epsilon(P^\epsilon B/D_*)\) in the normalized
square.

For unequal ratios the bin condition implies \(0<|\Delta|\ll D_*/B\). Take \(e_1\mid g\), and a
divisor \(d_1'\mid d_*\) of a fixed squarefree modulus coprime to every moving product. Impose
\(d_1'\mid\Delta\). Then the integers \(j\Pi'/e_1,i\Pi/e_1\) each have size \(O(D_*/e_1)\) and their
nonzero difference is a multiple of \(d_1'\) of size \(O(D_*/(Be_1))\), because \((e_1,d_1')=1\).
There are \(O(D_*/e_1)\) possibilities for the first nonzero signed integer and
\(O(D_*/(Be_1d_1'))\) for the nonzero difference. Either range smaller than its first permitted
nonzero absolute value contributes zero. Factoring the two chosen integers recovers
\(j,\Pi'/e_1,i,\Pi/e_1\) and then all the terminal assignments with divisor multiplicity. Hence
\begin{equation}\label{eq:10}
 \#\{\text{unequal same-bin pairs with } e_1\mid g,\ d_1'\mid\Delta\}
       \ll_\epsilon P^\epsilon D_*^2/(B e_1^2 d_1').
\end{equation}
Estimate \eqlink{10} counts the union of all bins. Summing \(\varphi(e_1)\sqrt{d_1'}\) times the
estimate bounds the sum of \(g\sqrt{(d_*,\Delta)}\) over unequal pairs, because \(g=\sum_{e_1\mid
g}\varphi(e_1)\) and \(\sqrt{(d_*,\Delta)}\le\sum_{d_1'\mid(d_*,\Delta)}\sqrt{d_1'}\). The two
resulting sums are \(\sum_{e_1\ll P^C}\varphi(e_1)/e_1^2\ll\log P\) and \(\sum_{d_1'\mid
d_*}1/\sqrt{d_1'}\le\tau(d_*)\). The normalized counting measure \(\mu=(B/D_*^2)\sum_{\rm
unequal}\delta_{(\gamma,\gamma')}\) therefore satisfies
\[
 \int 1\,d\mu\ll_\epsilon P^\epsilon,\qquad
 \int g\sqrt{(d_*,\Delta)}\,d\mu\ll_\epsilon P^\epsilon .
\]

\subsection{Complete sums at the surviving primes}\label{disp:local}

Fix two records. In the direct sum the period of the product divides \(rb_f[\Pi,\Pi']\), with
brackets denoting lcm. We use this common multiple even if a local function has smaller period. At a
prime unique to one moving product, the leading exponential in the product has the form
\(e_p(C/(n+t_0))\), where \(t_0=0\) or \(W_0l\), \(C\ne0\bmod p\). Indeed a contributing mode is
prime to that unique terminal prime in the individual record. Conjugation only changes the sign of
\(C\). At \(p\mid b_f\) (one frozen terminal) both records give the pole at \(n+W_0l=0\), with
combined numerator
\[
 \xi\,\overline{W_0c(b_f/p)}(j\bar\Pi-i\bar\Pi')\pmod p.
\]
At \(p\mid r\) both give the pole at \(n=0\), with numerator
\(\xi\,\overline{(W_0/p)c b_f}(j\bar\Pi-i\bar\Pi')\bmod p\). In both cases the numerator is a unit
times \(\Delta\), since \(\Pi\Pi'\) is invertible. This calculation also holds at a frozen prime
dividing \(l\). A constant term in any individual unique-prime transform has size \(1/(p-1)\). In a
complete sum of an expanded product, possibly translated, each monomial containing such a constant
contributes \(O(1)\) by absolute values. At \(p\mid g\) we allow the full \(O(p)\) without testing
its poles.

At each other prime with nonzero leading numerator, summing against an arbitrary linear twist is
\(O(\sqrt p)\). A single finite simple pole persists after adding the linear term. In the
correlation of a factor with its conjugate shifted by a nonzero class, there are two distinct finite
simple poles, both with nonzero coefficients. A function \(H^p-H+\mathrm{constant}\) with a finite
pole has order divisible by \(p\) there, which rules out degeneracy in both cases. The
rational-function Weil estimate gives the asserted bound, including the zero linear twist
\cite[(1.1), (1.12) and Theorem~1.1]{cp}. Deleting the unit exceptions changes the local complete
sum by \(O(1)\), since only a bounded number of residue classes occur per prime. At a prime dividing
a translate difference or a vanishing numerator we use \(O(p)\). Products of the absolute local
constants are \(O_\epsilon(P^\epsilon)\). The coordinate \(n=n_0+kc\,t\) preserves all these
conclusions, including pole separation. CRT factors a complete transform modulo the remaining
squarefree \(q_0\) into local transforms at appropriate linear twists. For \(q_0=1\) the complete
transform is just its single value.

\subsection{Completion with the physical phase}\label{disp:phase}

Suppose a periodic function \(F(t)\) of modulus \(q_0\) satisfies
\[
 \left|\sum_{t\bmod q_0}F(t)e_{q_0}(ht)\right|\ll_\epsilon P^\epsilon G\sqrt{q_0}
 \qquad(h\bmod q_0).
\]
Let \(J_c^{-1}\sum_t F(t)w_1(t)e(\phi(t))\) have \(w_1\) smooth on length \(O(J_c)\), as above. We
use \(\phi=\alpha/n\) or \(\phi=\alpha/(n+kc d)-\alpha/n\) for a nonzero integer spacing
\(d=O(J_c)\), on the support where both denominators are positive and comparable to \(V\). Write
\(u=t/J_c\) and \(\Phi(u)=\phi(J_cu)\), so \(n/V=n_0/V+u\). Set
\[
 Y_b=|\alpha|/V\quad\hbox{or}\quad Y_b=(|\alpha|/V)|d|/J_c,
\]
respectively. On the common positive dyad, differentiating \(1/v\) twice gives a quantity of order
one. For the difference, \(2(v+d/J_c)^{-3}-2v^{-3}\) has absolute size comparable to \(|d|/J_c\) by
the mean-value theorem along this positive segment. Thus \(|\Phi''(u)|\asymp Y_b\), and
\(|\Phi^{(i)}(u)|\ll_i Y_b\) for \(i\ge1\). These bounds also cover \(\alpha=0\) in the
nonoscillatory case.

Poisson in \(t\bmod q_0\) gives the sum of the normalized integrals
\[
 {\cal I}_h=\int w_1(J_c u)e(\Phi(u)-hJ_c u/q_0)\,du
\]
times their complete transforms divided by \(q_0\). For \(Y_b>1\), there are \(O(1+q_0Y_b/J_c)\)
modes with \(|h|J_c/q_0\le C(1+Y_b)\). Each costs \(O_\epsilon(P^\epsilon/\sqrt{Y_b})\). Indeed the
derivative of the rescaled phase minus its linear twist is monotone with slope of absolute size
\(\gg Y_b\). The part on which it is at most \(\sqrt{Y_b}\) in absolute value has length
\(O(Y_b^{-1/2})\), and integration by parts on each complementary interval costs the same with the
first-derivative norm of \(w_1\). Apply this on an enclosing interval where both denominators stay
on positive dyads. For \(Y_b\le1\) these modes cost \(O_\epsilon(P^\epsilon(1+q_0/J_c))\) in total.
For the remaining nonzero modes, with \(\lambda_h=|h|J_c/q_0>C(1+Y_b)\), the phase derivative has
size \(\gg\lambda_h\) everywhere. Two integrations by parts give
\(O_\epsilon(P^\epsilon\lambda_h^{-2})\), since the second and third derivatives cost
\(O(Y_b)\ll\lambda_h\) and the amplitude has two scaled derivatives. The sum of these bounds is
\(O_\epsilon(P^\epsilon(1+q_0/J_c))\), by summing \(h^{-2}\) above the cutoff. Combining and
multiplying by \(G/\sqrt{q_0}\) proves the normalized estimate
\begin{equation}\label{eq:11}
 \ll_\epsilon P^\epsilon G\left(q_0^{-1/2}
                 +\frac{\sqrt{q_0(1+Y_b)}}{J_c}\right).
\end{equation}
Estimate \eqlink{11} uses the curvature of the actual difference, including nearly equal
frequencies. The bin-width upper bound for \(Y_b\) can now be inserted on the right.

\subsection{Translation by a divisor of the period}\label{disp:shift}

For this step write a normalized sum as \(I=J_c^{-1}\sum_t D(t)f(t)\), with \(D\) of period \(p_0\)
and bounded by \(P^\epsilon\), and \(f\) containing the remaining periodic part, phase and compact
amplitude. For \(c\le A/2\) take \(a_c=\lfloor A/c\rfloor\ge2\). The prescribed scales give \(p_0
a_c\ll J_c\). Translating the entire sum by \(jp_0\), using the periodicity of \(D\), and averaging
yields the identity
\[
 J_c I=\sum_t D(t)\frac1{a_c}\sum_{j=1}^{a_c} f(t+jp_0).
\]
The union of the shifted supports is contained in an interval of length \(O(J_c)\). Cauchy there,
extension of the squared inner sum by zero to all integers, and a change of the summation variable
give
\[
 |I|^2\ll_\epsilon P^\epsilon\left\{\frac1{a_c}
  +\frac2{a_c^2}\sum_{h=1}^{a_c-1}(a_c-h)
       \left|\frac1{J_c}\sum_t f(t+p_0h)\overline{f(t)}\right|\right\}.
\]
The diagonal uses \(\sum_t|f(t)|^2\ll_\epsilon J_cP^\epsilon\). Both translated amplitudes keep
their derivative bounds, with support on the common positive dyad. For \((p_0,q_0)=1\), the spacing
\(p_0 h\) gives a bad-prime multiplier at most \(\sqrt{(q_0,h)}\) in the complete bound, beyond the
already allowed bad primes. At each fixed record or record pair its average is
\(O_\epsilon(P^\epsilon)\), using
\[
 \frac1{a_c}\sum_{h=1}^{a_c}(q_0,h)
 =\frac1{a_c}\sum_{d\mid q_0}\varphi(d)\lfloor a_c/d\rfloor
 \le\tau(q_0).
\]
We apply this divisor bound to the shifts at fixed records before averaging over the records. See
also \cite[Section~4]{irving} and \cite[Proposition~4.12]{polymath}.

\subsection{Four choices of the remaining modulus}\label{disp:rows}

For a scale \({\cal Q}\) put \(\mathcal U_c({\cal Q},Y)={\cal Q}^{-1/2}+\sqrt{{\cal Q}(1+Y)}/J_c\).
We keep the arithmetic weight explicit until the appropriate average. Factors \(P^{O(\eta)}\) in
\(1+Y\) can be absorbed into the final \(P^\epsilon\).

\paragraph{Direct completion.} For an unequal pair retain the entire period \(q_0=r b_f[\Pi,\Pi']\).
Then \(q_0g\asymp{\cal Q}=R W^{2+\nu}\), and the local argument gives \(G\ll_\epsilon
P^\epsilon\sqrt{g\,(r b_f,\Delta)}\). The two terms of \eqlink{11} are bounded, up to constants and
\(P^\epsilon\),
\[
 \frac{g\sqrt{(r b_f,\Delta)}}{\sqrt{\cal Q}},\qquad
 \sqrt{(r b_f,\Delta)}\,\frac{\sqrt{{\cal Q}(1+TP^\eta/B)}}{J_c}.
\]
Taking \(d_*=r b_f\) in the determinant count bounds both weights in the \(\mu\)-integral. Adding
the coincident contribution and taking the square root from the bin inequality bounds the absolute
normalized sum by
\[
 \ll_\epsilon P^\epsilon
       \left[(B/D_*)^{1/2}+\mathcal U_c({\cal Q},TP^\eta/B)^{1/2}\right].
\]

\paragraph{Translate by the outer divisor.} On an unequal pair put the local factor at \(r\),
including its unit mask, into \(D(t)\) of period \(p_0=r\). Then \(q_0=b_f[\Pi,\Pi']\),
\(q_0g\asymp{\cal Q}=W^{2+\nu}\), and \(r\) is a unit at every prime of \(q_0\). In a translate
difference the shared moving primes cost \(g^{1/2}\), the frozen primes cost \((b_f,\Delta)^{1/2}\),
and coincidences of the translates cost \((q_0,h)^{1/2}\) beyond these factors. Their product
multiplies the square-root bound for the complete transform. The real phase has size
\[
 Y_b\ll (TP^\eta/B)\,r h/J_c
       \le Y_{\rm out}:=(CTP^\eta/B)\,r a_c/J_c .
\]
Average \((q_0,h)^{1/2}\) at fixed records by the shift average. Substituting \(q_0\asymp{\cal
Q}/g\) gives
\[
 |I_{\gamma,\gamma'}|^2\ll_\epsilon P^\epsilon
 [a_c^{-1}+g\sqrt{(b_f,\Delta)}\,\mathcal U_c({\cal Q},Y_{\rm out})].
\]
Integrate \(|I|\) against \(\mu\) using \(\int |I|\,d\mu\le(\int1\,d\mu\int |I|^2\,d\mu)^{1/2}\),
with \(d_*=b_f\) in the count. After the bin square root the unequal part is
\(\ll_\epsilon P^\epsilon[a_c^{-1}+\mathcal U_c({\cal Q},Y_{\rm out})]^{1/4}\).
The coincident cost is again \(\ll_\epsilon P^\epsilon(B/D_*)^{1/2}\). These calculations allow both
\(\nu=1,2\) whenever the corresponding outer-period row is used.

\paragraph{Translate by the moving pair.} Freeze \(a_2=b_f\), take \(\nu=1\), and write the two
moving terminals as \(a_1,\widetilde a_1\). For the actual pair use
\[
 p_0=[a_1,\widetilde a_1]=a_1\widetilde a_1/g,\qquad
 q_0=r b_f\asymp{\cal Q}=RW .
\]
All moving-prime factors, even those at \(g\), divide the period of \(D(t)\). Choose \(D\) as their
product, of period dividing \(p_0\) and supremum \(O_\epsilon(P^\epsilon)\). Both \(a_1\) and
\(\widetilde a_1\) are prime to \(rb_f\), hence so is their lcm. Its size is at most \(C W^2\). The
shift uses the integer \(p_0\) for this pair. The only remaining poles have base \(n\) at \(r\) and
\(n+W_0l\) at \(b_f\). At \(p\mid q_0\) with \(p\nmid h\Delta\), the two pole locations in the
leading correlation differ by \(kc\,p_0h\ne0\bmod p\). Both residues are nonzero, by the two
explicit numerators above. The local bound is \(O(\sqrt p)\) at every linear twist by the pole
criterion in Section~\ref{disp:local}. With \(p\mid\Delta\) or \(p\mid h\), \(O(p)\) suffices. Thus
\[
 G\ll_\epsilon P^\epsilon\sqrt{(r b_f,\Delta)(q_0,h)},\qquad
 Y_b\ll (TP^\eta/B)\,p_0 h/J_c
       \le Y_{\rm mov}:=(CTP^\eta/B)\,W^2a_c/J_c .
\]
There is no shared-prime multiplier from the removed period. Applying completion and summing the
shifts at this pair gives
\[
 |I_{\gamma,\gamma'}|^2\ll_\epsilon P^\epsilon
      [a_c^{-1}+\sqrt{(rb_f,\Delta)}\,\mathcal U_c({\cal Q},Y_{\rm mov})].
\]
The upper bound on \(Y_{\rm mov}\) is independent of the moving pair. The weighted determinant count
with \(d_*=rb_f\) bounds the integral of its gcd multiplier. Cauchy in \(\mu\) and then the bin
square root give exactly
\[
 \ll_\epsilon P^\epsilon
 \left[(B/D_*)^{1/2}+
                  \{a_c^{-1}+\mathcal U_c(RW,Y_{\rm mov})\}^{1/4}\right].
\]
This order of the two squares permits arbitrary \(\beta_n\) and joint signed modulus weights. The
determinant diagonal was removed before choosing the pair's period. For instance \(k=4,\ r=5,\ c=3,\
b_f=11,\ (a_1,\widetilde a_1)=(13,17),\ (j,i)=(1,3)\) give \(p_0=221,\ \Delta=-22\). For a common
target prime to \(3\cdot5\cdot11\cdot13\cdot17\), the frozen leading numerator vanishes at 11 even
when \(11\mid l\). At 5 it is nonzero. A shift with \(5\nmid h\) leaves two distinct poles there.

\paragraph{A single record with a smooth second variable.} Return to the Poisson expression before
the bin square and fix \(a_1,a_2,j\). The function \(\beta_n\overline{\beta_{n'}}A_\gamma(n)\) is
smooth on the progression by hypothesis, also after division of the original smooth slot. Its scaled
derivatives obey the same bounds. Keep it inside \(f\). Remove only the factor at \(a_1\), with
period \(p_0=a_1\). The remaining period is \(q_0=r a_2\asymp{\cal Q}=RW\). Each factor of \(a_1\)
is coprime to \(q_0\). At \(p\mid r\) the single numerator is \(j\) times a unit. At \(p\mid a_2\),
a record with \(p\mid j\) contributes zero in the original transform. For every surviving \(p\mid
a_2\) the leading pole at \(n+W_0l=0\) has nonzero coefficient. The shift by the integer \(a_1h\)
now gives
\[
 G\ll_\epsilon P^\epsilon\sqrt{(r,j)(q_0,h)},\qquad
 Y_b\ll TP^\eta a_1 h/J_c
       \le Y_{\rm sm}:=CTP^\eta W a_c/J_c .
\]
Let \(I_\gamma\) denote the single-record sum divided by \(J_c\), with its scalar omitted. The
translation and completion estimates, followed by the shift average at this record, give
\[
 |I_\gamma|^2\ll_\epsilon P^\epsilon
       [a_c^{-1}+\sqrt{(r,j)}\,\mathcal U_c(RW,Y_{\rm sm})].
\]
Sum with reference mass \(B_0W^2\) over the two terminals and all nonzero signed modes. At fixed
terminals,
\(\sum_{1\le |j|\le B_0}(r,j)\le 2\sum_{d\mid r}\varphi(d)\lfloor B_0/d\rfloor\le2B_0\tau(r)\).
Thus the squared bound averages to \(O_\epsilon(P^\epsilon[a_c^{-1}+\mathcal U_c(RW,Y_{\rm sm})])\).
Cauchy for the mean absolute value takes one square root. Averaging one record at a time removes the
frequency-pair diagonal and the bin factor.

\subsection{Restoring the shared divisor, shifts and outer square}\label{disp:assembly}

The preceding normalized bounds apply separately for each \(r,l,c,n_0\) and each frozen terminal.
Denote the bound at \(c\), without its harmless \(P^\epsilon\), by \(E_c\). In the one-moving case
sum \(O(W)\) choices of \(b_f\) times \(D_*\asymp B_0W\). The two-moving case has \(D_*\asymp
B_0W^2\), and the smooth case uses that same reference mass directly. Sum at most \(kc\) classes,
each with normalization \(J_c\), so that \(kcJ_c=V\). Restore \(c/Z\) from Poisson and \((c,l)/c\)
from the shared primes. At a fixed \(r\), the absolute resulting contribution at \(c\) to the first
square is at most
\[
 \begin{split}
 &\ll_\epsilon P^\epsilon\frac cZ\,V\, B_0W^2
                   \sum_{0<|l|\ll K}\frac{(c,l)}c\, E_c\\
 &\ll_\epsilon P^\epsilon\,\frac{KVS^2}{c^3} E_c .
 \end{split}
\]
Indeed \(\sum_{0<|l|\ll K}(c,l)\ll K\tau(c)\) by the divisor sum, \(W=S/c\), and \(cB_0/Z=P^\eta\).
This extraction is made with the *absolute value of the fixed-class scalar*. No averaging under a
complex sign or independence of terminal weights is required. With every inner sum estimated
trivially the same formula holds with \(E_c=1\). Hence in all translated cases the part \(c>A/2\),
where \(a_c\) could be too short, costs \(O_\epsilon(P^\epsilon KVS^2 A^{-2})\) per \(r\).

For the remaining range let \(\mathcal D={\cal Q}|_{c=1}\) denote the dyadic scale, and write
\({\cal Q}=\mathcal D/c^\lambda\). In the direct and outer cases \(\lambda=2+\nu\). In the moving
and smooth cases \(\lambda=1\). The three translating periods are bounded by constants times
\(P_0=R,S^2,S\), respectively. Since \(a_c\asymp A/c,\ J_c=J/c\), the phase bounds above are
respectively at most \(C TP^\eta P_0 A/(BJ)\) in the arbitrary cases and \(C TP^\eta P_0 A/J\) on
the smooth row. For moving and smooth periods the sharper bounds include \(c^{-2}\) and \(c^{-1}\),
respectively. In particular the shift support requirement follows from \(P_0A\ll J\) for every
\(c\le A/2\).

For an explicit check of the \(c\)-sum, if the power of \(\mathcal U_c\) in the unsquared normalized
record bound is \(\gamma\), its two terms grow relative to \(c=1\) by at most
\(c^{\lambda\gamma/2}\) and \(c^{(1-\lambda/2)\gamma}\). This follows by substituting \({\cal
Q}=\mathcal D/c^\lambda,\ J_c=J/c\) separately in the two summands. Here \(\gamma=1/2\) for direct
and smooth, and \(1/4\) for the two arbitrary translates. The shift diagonal grows by \(c^\gamma\)
on a translated row. The separate bin diagonal has
\[
  (B/D_*)^{1/2}
   =(B/(Z S^\nu P^\eta))^{1/2}\,c^{(1+\nu)/2}.
\]
All exponents of \(c\) are at most \(3/2\), so \(\sum_{c\ge1}c^{-3}c^{3/2}<\infty\). The tail cost
after the outer normalization is \(O_\epsilon(P^\epsilon ZA^{-2})\), bounded by its row's
shift-diagonal allowance.

Finally multiply the variance at each \(r\) by \(RU\), sum \(O(R)\) moduli \(r\), and divide by
\((H_*/k)^2\). The common off-diagonal prefactor is
\[
 \frac{R^2U KVS^2}{(H_*/k)^2}=Z\,\frac{UV}{X}\asymp Z .
\]
The bin term becomes \((ZB/S^\nu)^{1/2}\) after absorbing \(P^{-\eta/2}\). Direct completion
contributes \(Z[\mathcal D^{-1/4}+\mathcal D^{1/4}J^{-1/2}(1+T/B)^{1/4}]\) with \(\mathcal
D=RS^{2+\nu}\). The arbitrary translations give \(Z[A^{-1/4}+\mathcal D^{-1/8}+\mathcal
D^{1/8}J^{-1/4}(1+TP_0A/(BJ))^{1/8}]\), with \((P_0,\mathcal D)=(R,S^{2+\nu})\) or \((S^2,RS)\). The
smooth translation gives \(Z[A^{-1/2}+(RS)^{-1/4}+(RS)^{1/4}J^{-1/2}(1+TSA/J)^{1/4}]\). Adding the
two first-square diagonals proves \eqlink{8}. The argument permits \(r=1\) and composite or unit
moving factors, with empty products equal to one.

\paragraph{The full-interval specialization.} In the notation of Polymath8a
\cite[Section~5]{polymath}, set \(k=1,\ H_*=X=UV,\ T=B=1,\ \nu=2\). Their variables are \(M=U,\
N_{\rm PM}=V,\ Q=S\). Then \(Z=RQ^2/M,\ J=N_{\rm PM}\). The square of the bin term is \(R/M\), and
the square of the incomplete direct term, up to the constant from \(1+T\), is
\(Q^6R^{5/2}/(M^2N_{\rm PM})\). These are the corresponding two terms of \cite[(5.36) and
Remark~5.11]{polymath}. The short physical window here introduces the factor \(T\), the signed bin
width, and the derivative at the actual reciprocal phase.

\section{Verification of the levels}\label{sec:6}

Measure exponents in the ambient \(P\). Let \(v\) be the exponent of the second physical group
\emph{before} \eqlink{6}, and let \(r',s'\) be the dyadic exponents of \(R,S_0\). Write
\(\delta=\log_P(k/2)\in[0,0.000050]\) for the stride exponent. Then \(k=2P^\delta\). The factor 2,
fixed dyadic factors, and the discrepancy between physical and normalized exponents cost
\(O(1/\log P)\). In the following closed tests put
\[
 j=v-\delta-0.000001,\qquad z=\delta+r'+2s'+v-h,\qquad \tau=1-h .
\]
Here \(j\) is a conservative exponent for \(J\), and \(z,\tau\) give \(Z_1,T\) up to bounded
factors. The four domain margins, in the order \(K,S_0,J/S_0,W'/(kRS_0^2)\), are
\[
 h+v-1-\delta-r'-0.000001,\quad s',\quad j-s',\quad h-\delta-r'-2s'-0.000001 .
\]
The millionth also covers the \(10^{-9}\) exponent loss on the divided smooth slot. Define
\(\beta=\log_P{\cal B}\), \(t=\log_P A\), and \(x_+=\max(x,0)\). Taking exponents in
\eqlink{8} gives these additional positive margins for the \emph{squared} error. The quantity
\(c_0\) is the exponent of \(D_b\), and \(p_0\) in these tests is the exponent of \(P_0\).

For direct completion with \(m=1,2\), put \(c_0=r'+(2+m)s'\). The
three margins are
\[
 (ms'-z-\beta)/2,\qquad c_0/4-z,\qquad
 j/2-c_0/4-z-(\tau-\beta)_+/4 .
\]
For a translate with arbitrary coefficients put \((p_0,c_0)=(r',3s')\)
or \((2s',r'+s')\), according to the period removed. The margins are
\[
 \begin{gathered}
 (s'-z-\beta)/2,\quad j-p_0-t,\quad t/4-z,\quad c_0/8-z,\\
 \bigl[2j-c_0-8z-(\tau+p_0+t-j-\beta)_+\bigr]/8 .
 \end{gathered}
\]
For a smooth translate put \((p_0,c_0)=(s',r'+s')\) and use
\[
 j-p_0-t,\quad t/2-z,\quad c_0/4-z,\quad
 \bigl[2j-c_0-4z-(\tau+p_0+t-j)_+\bigr]/4 .
\]

For a physical cell \([v_0,v_1]\) of level \(d\) choose a terminal cap \(\sigma\), put
\(\rho=d-\sigma\), and impose
\[
 0\le r'\le\rho,\qquad \theta-\rho\le s'\le\sigma,\qquad \theta=h-0.500130 .
\]
The small dyadic endpoint shifts cost \(O(1/\log P)\) and are absorbed by the strict surplus.
We require \(0<\theta-\rho\le\sigma<d\), and \(\max(\sigma,\rho)\ge 0.310\) on primes. In
\appcert{} the list of trial caps is finite and explicit. For a cap set
\(z_{\max}=0.000050+d+\sigma+v_1-h\). Allow \(\beta=m\sigma-z_{\max}-0.000100\) when
nonnegative, and also \(\beta=0\) for a direct completion. On a smooth slot take \(\beta=0\).
A translate has \(t=4(z_{\max})_++ 0.000100\) for an arbitrary slot and \(t=2(z_{\max})_++
0.000100\) for a smooth slot. Rounding \(P^\beta,P^t\) to integers changes constants only.
Each tested function is affine or affine minus a positive multiple of a positive part of an
affine function. It is therefore concave on the rectangle in \(v,\delta,r',s'\). Every point
is a convex combination of the 16 corners. A single choice of cap, method, \(\beta,t\) passing
all 16 corners proves the whole cell.

\begin{table}[htbp]
\centering
\caption{Levels and numbers of cells certified by each completion. The last
row gives the least margin among the domain and squared-error tests.}
\label{tab:cells}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Primes at \(Y\) & Triples at \(N\)\\
\midrule
Length exponent \(h\) & 0.999990 & 0.914990\\
Low-conductor exponent \(\theta\) & 0.499860 & 0.414860\\
High level \(d\) & 0.513000 & 0.423337 to 0.456199\\
\addlinespace
Smooth translate & 429 & 0\\
Outer translate & 0 & 72\\
Moving translate & 203 & 150\\
Direct, one moving factor & 339 & 27\\
Direct, two moving factors & 215 & 85\\
\midrule
Total & 1,186 & 334\\
Least margin & \(200/(8\cdot10^6)\) & \(155/(8\cdot10^6)\)\\
 & \(=0.000025\) & \(=0.000019375\)\\
\bottomrule
\end{tabular}
\end{table}

For primes the cells have width \(0.000160\), with the last cell in
each range shortened at the endpoint. The smooth range is
\([0.310494,0.379006]\). The range for arbitrary coefficients is
\([0.378994,0.500000]\). At \(v=1/2\) the groups may be taken in either
order. The 334 triple cells cover \([0.333000,0.500000]\) in steps of
\(0.000500\), each at its listed level. For instance, on
\([0.443500,0.444000]\) one can take
\[
 d=0.442283,\qquad \sigma=0.083923,\qquad \rho=0.358360 .
\]
Then
\(z_{\max}=0.055266\), and moving-pair translation gives
\(c_0/8-z=0.442283/8-0.055266=0.000019375\) at the upper corner. \appcert{} checks all
\(16(1186+334)=24320\) corners with exact integers. The padding at the ends, the smaller
member of the actual split, and ordinary treatment of boxes crossing a level boundary in
\seclink{4} cover the change from log-exponent coordinates to actual dyads.

The first smooth cell puts a limit on the available prime level even
before subtracting the switched costs. Take
\([v_0,v_1]=[0.310494,0.310654]\), \(h=0.999990\) and
\(\delta=0.000050\). At \(v_0\) the first domain test gives
\(\rho<0.310433\). At \(v_1,\ r'=\rho,\ s'=\sigma\), the last smooth
test requires \(2j>d+4z\). Substituting
\(\sigma=d-\rho,\ j=v_1-\delta-0.000001\) and
\(z=\delta+d+\sigma+v_1-h\) gives \(9d<4.620082\).
Conversely \(d=0.513330,\ \rho=0.310423,\ \sigma=0.202907\) and
\(t=0.054002\) pass all 16 corners of this cell with least margin
\(0.000010\). This calculation concerns the particular smooth
estimate and the stated cell.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:P}]

For \(e\le Y^{0.499860}\), \seclink{3} gives the model and every fixed log saving on each
actual piece. For \(e>Y^{0.499860}\), the prime identity, its free-slot cases, and the packed
lower and marked upper supports of \seclink{4} produce exactly \eqlink{7}. Take the square
root of \eqlink{8} with the prime column of Table~\ref{tab:cells}. Sum over the fixed number
of convolution types, polylogarithmically many dyads, and the two reciprocal cofactors. The
divided term has normalization \(W/(kd_1)\), at most \(W/k\). Choose the Fourier truncation
and divisor-bound exponents sufficiently small after the displayed margins and \(10^{-9}\)
cutoff. The error from genuinely large \(d_1\) then also has a power saving. The total high
part is \(O_A(W/(kL^A))\) for every fixed \(A\). Since \(\varphi(q)\le k\), summation over the
window partition gives \eqlink{P}.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:S}]

Take \(P=N\). For the low part of every box use the true prime factors and the reflected
interval length in \seclink{3}. Each interior triple above the ordinary range has its actual
largest-prime split and the corresponding bound in \eqlink{8}, giving \(O_A(W/(kL^A))\) on the
signed upper polynomial. Quartets and boundary boxes use only the low-conductor part. Summing
the pieces and increasing the initial accuracy by the fixed power needed for the box count
gives \eqlink{S} in the normalization stated in \seclink{2}. Both derivations are
unconditional. Their main terms use the possibly ineffective small-conductor estimate.
\end{proof}

\subsection{Direct completion at \texorpdfstring{\(u=15/16\)}{u = 15/16}}\label{sec:short}

At this value take \(Z=Y^{0.499860}=N^{D_0}\), with \(D_0=0.46861875\).
For both prime polynomials in Proposition~\ref{prop:P} every inducing
conductor now satisfies \(e\le Z\). The proof in \seclink{3} therefore
applies to these weights directly. The reflected length permits
\(h=0.937490,\ \theta=0.437360\), since \(0.9375(0.99999)=0.937490625\). The argument in
\seclink{3} applies with at least its previous length surplus. Every quartet uses the ordinary
level \(\theta\). For a triple cell with left endpoint \(v_0\), set
\[
 t(v_0)=10^{-6}\left\lfloor 10^6(h-2/3+5v_0/12)\right\rfloor-0.000400,\qquad
 d=\begin{cases}
       \theta,&t(v_0)\le\theta,\\
       t(v_0)+0.000040,&t(v_0)>\theta .
   \end{cases}
\]
On the 198 cells with \(d>\theta\) put
\(\rho=v_0-(1-h)-0.000050-0.000300,\ \sigma=d-\rho\).
Use direct completion with two moving terminals and one frequency interval
(\(m=2,\ \beta=0\) in the exponent tests). The three additional
inequalities are
\[
  2s'>z,\qquad r'+4s'>4z,\qquad
  2j>r'+4s'+4z+1-h .
\]
For the last one take \(r'=\rho,\ s'=\sigma,\ \delta=0.000050\) and
\(v=v_0+0.000500\). Each substitution decreases the difference between
the two sides. At this corner a lower bound for the difference is
\[
 12(0.000360)-13(0.000050)-7(0.000300)-2(0.000001)-2(0.000500)
 =0.000568 .
\]
Over all 3,168 corners, the minima in millionths for the four domain
tests and the three direct tests are respectively
\[
 (299,\ 720,\ 301543,\ 400487),\qquad (800,\ 272048,\ 568).
\]
After the divisions appropriate to the squared bound the least margin
is \(568/(4\cdot10^6)=0.000142\). The other 136 cells, all quartets
and boxes crossing a level boundary use only \seclink{3}. This proves
the required product estimate at levels from \(0.437360\) to \(0.478588\).
The calculation in \appcert{} tests all 16 corners of every direct cell.

\section{Evaluation of the sieve lower bound}\label{sec:7}

Uniformly for \(\alpha\) in any fixed compact subinterval of \((0,\infty)\), Mertens gives
\[
 \frac{V_{N,q}(N^\alpha)}{V_{N,q}(N^a)}=\frac{a}{\alpha}(1+o(1)).
\]
Indeed \((1-1/(\ell-1))/(1-1/\ell)=1-(\ell-1)^{-2}\) at an odd prime.
For \(\eta=\min(a,\alpha)\) at most \(\log(Nq)/(\eta L)\) prime divisors
of \(Nq\) are at least \(N^\eta\). Their total reciprocal mass thus tends
uniformly to zero. The full product gives \(V_{N,q}(N^a)\gg1/L\). The error bounds \eqlink{P}, \eqlink{S}
with sufficiently large fixed \(A\) are therefore \(o(M_q)\) after the partitions used above.

On the physical prime side \(\int_I dy/\log y=(1+O(1/L))H/\log Y\). On a product of \(j\)
primes change the last coordinate to \(y/\prod_{\nu<j}p_\nu\) at fixed \(y\in N-I\), and write
\(t_\nu=\log_N p_\nu\). The Jacobian and last logarithm give \(dy/L\) times
\[
 d\mu_j=\frac{dt_1\cdots dt_{j-1}}{t_1\cdots t_j},\qquad
 t_j=\log_N y-\sum_{\nu<j}t_\nu .
\]
Since \(N/4\le y\le N\) we can replace \(\log_N y\) by 1 in the limiting domain. All factors
in the denominator are bounded away from zero. The added collars for ordering, marks, and the
finitely many changes of level have \(o(1)\) measure uniformly, including at \(u=1\). Thus the
factor on \(d\mu_j\) is \(H/\log N\). Dividing by the prime normalization in \eqlink{1}
multiplies \emph{each} switched contribution by \(u=\log Y/\log N\).

In one band \(l\le u\le r\) set \(D_0=0.513l\), so the original level \(N^{D_0}\) is allowed
throughout. The probability of the prescribed mark \(m\mid N-p\) in \eqlink{P} is \(1/(m-1)\).
On \(m=N^t,\ a\le t\le b\), partial summation gives \(dt/t\) after summing the primes.
Omitting the finitely many factors of \(Nq\) in this range changes the integral by \(o(1)\).
The lower coefficient for the two original terms of \eqlink{2}, in units of \(M_q\), is
\begin{equation}
 f_1(D_0/a)-\tfrac12\int_a^b F_1((D_0-t)/a)\frac{dt}{t}+o(1). \label{eq:12}
\end{equation}
For \(D_0-t<2a\), use the upper sieve at \(N^{(D_0-t)/2}\). Its ratio to \(V_{N,q}(N^a)\)
times \(F_1(2)\) is \(Ea/(D_0-t)+o(1)\), giving the very same integrand, since \(1<(D_0-b)/a\)
and \(sF_1(s)=E\) there. For other marks use \(N^a\).

\subsection{The three switched integrals}

For a switched box of level exponent \(d\) in \eqlink{S},
\(V_{N,q}(N^{d/2})F_1(2)/V_{N,q}(N^a)=(1+o(1))Ea/d\). This multiplies \(d\mu_j\) on the ordered
simplex. Write \(C_{3,0},C_{3,1},C_{4,1}\) for the resulting integrals,
including their weights in \eqlink{2} and before multiplication by \(u\).
Let \(w\) be the largest triple exponent, \(R_0=1-w\), \(b_0=b\) and \(b_1=a\).
The least exponent ranges from \(t_0\) to \(t_1\), where
\[
 t_0=\max(b_i,1-2w),\qquad
 t_1=
 \begin{cases}
 \min(R_0/2,R_0-b)&(i=0),\\
 \min(R_0/2,R_0-b,b)&(i=1).
 \end{cases}
\]
The interval for the least exponent \(t\) comes from \(t\le R_0-t\le w,\ R_0-t\ge b\), with
the prescribed mark condition for \(t\). Integrating \(dt/[t(R_0-t)]\) gives
\begin{equation}
 C_{3,i}=\frac{Ea}{1+i}\int_{1/3}^{1-b-b_i}
   \frac{1_{t_1>t_0}}{wR_0\,d(\min(w,1-w))}
   \log\!\frac{t_1(R_0-t_0)}{t_0(R_0-t_1)}\,dw,\qquad i=0,1. \label{eq:13}
\end{equation}
The integrand is taken to be zero on an empty least-factor interval. The notation \(d(\cdot)\)
gives the level from \seclink{6}. The ordinary choice at cell boundaries changes the limiting
integral by zero.

For the one-mark quartet, the other three exponents are at least \(b\) with sum \(1-t\).
Rescale them to sum 1 and write \(G_3(T_0)\) for their ordered simplex mass with minimum
\(1/T_0\), in the measure \(dx_1dx_2/(x_1x_2x_3)\). At \(T_0=3\) the mass vanishes.
Differentiating the lower endpoint \(x_1=1/T_0\) gives \(G_3'(T_0)=\log(T_0-2)/(T_0-1)\).
Indeed, with \(R=1-1/T_0\), the remaining integral is \(\int_{1/T_0}^{R/2}
dv/[v(R-v)]=\log(T_0-2)/R\), and the moving endpoint contributes \(1/T_0\). The scaling of the
two coordinates and the three denominators contributes \(1/(1-t)\). Hence
\begin{equation}
 C_{4,1}=\frac{Ea}{2d_4}\int_a^{1-3b}\frac{G_3((1-t)/b)}{t(1-t)}\,dt,\qquad
 G_3(3+z)=\int_0^z\frac{\log(1+y)}{2+y}\,dy,\qquad d_4=0.414860 . \label{eq:14}
\end{equation}
We have \(0\le z<0.21\). The absolute coefficient of degree \(i\ge1\) in the integrand power
series is \(c_i=\sum_{j=1}^i1/(j2^{i-j+1})\) with sign \((-1)^{i-1}\). Since
\(c_{i+1}=c_i/2+1/(2(i+1))\le3c_i/2\), its alternating series through degree 9 gives an upper
bound throughout this interval. Integrate this upper polynomial term by term to enclose
\(G_3(3+z)\).

\subsection{The two prime-sum integrals and the subtraction}

For the lower term of \eqlink{12}, \(5<s=D_0/a<6\). Integrate the delay equations of
\seclink{1}, first for \(F_1\), then for \(f_1\), interchanging the two finite integrals. This
gives
\begin{equation}
 \begin{split}
 sf_1(s)/E
   &=\log(s-1)+\int_3^{s-1}
          \frac{\log(v-2)\log((s-1)/v)}{v-1}\,dv,\\
 xF_1(x)/E
   &=1+\int_3^x\frac{\log(v-2)}{v-1}\,dv\quad (3\le x\le5).
 \end{split} \label{eq:15}
\end{equation}
For \(1\le x\le3\) the last integral is replaced by zero. In the mark term of \eqlink{12}
integrate \(dt/[t(D_0-t)]\) first. With \(L_1(t)=\log[t(D_0-a)/(a(D_0-t))]\) and
\(u_1=(D_0-a)/a\), its positive contribution to be subtracted is
\begin{equation}
 \frac{Ea}{2D_0}\left(L_1(b)+
       \int_3^{u_1}\frac{\log(v-2)L_1(\min(b,D_0-av))}{v-1}\,dv\right). \label{eq:16}
\end{equation}

\appcert{} uses outward rectangles in \eqlink{13}--\eqlink{16}. In the lower integral of
\eqlink{15} take \(\log(v-2)\) at the left end, and \(\log((s-1)/v)\) and \(1/(v-1)\) at the
right. For the upper integral in \eqlink{16} take the increasing log at the right, and the
other two positive factors at the left. In \eqlink{13} enlarge the least-factor interval over
the \(w\)-cell, use the least possible \(d,w,R_0\), and evaluate the log with the smallest
\(R_0\), since at fixed \(t_0<t_1\) this logarithm decreases with \(R_0\). The certificate
verifies that the enlarged endpoints stay below that smallest \(R_0\). In \eqlink{14} use
\(t\) from the left end and \(1-t\) from the right in the denominator. The upper polynomial is
evaluated at the left end's \(z\), since the true \(G_3\) is increasing in \(z\). The
resulting inequalities bound each exact integral from the stated side.

Denote the lower term of \eqlink{12} by \(F_{\rm low}=f_1(D_0/a)\)
and its positive mark integral by \(F_{\rm mark}\), including the factor
\(1/2\). For \(l\le u\le r\) the level \(D_0=0.513l\) is available
on the entire band. Since all three switched integrals are positive,
\eqlink{2} gives
\[
 \frac{G}{M_q}\ge F_{\rm low}-F_{\rm mark}
             -r(C_{3,0}+C_{3,1}+C_{4,1})+o_D(1).
\]
Table~\ref{tab:terms} shows the subtraction on the first band.
For the next ten bands the three switched integrals have the same
upper bounds, while \(F_{\rm low},F_{\rm mark}\) are evaluated at the
new \(D_0\). Table~\ref{tab:bands} gives all eleven results.

\begin{table}[htbp]
\centering
\caption{Directed bounds for the subtraction. The last column uses the
levels of Section~\ref{sec:short}.}
\label{tab:terms}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & \(0.915\le u\le0.9151\) & \(u=15/16\)\\
\midrule
\(F_{\rm low}\), lower       & 0.998449157134350941 & 0.998413639688187841\\
\(F_{\rm mark}\), upper      & 0.665810621423057696 & 0.667204767962722972\\
\(C_{3,0}\), upper           & 0.039504437352400155 & 0.038664373471630222\\
\(C_{3,1}\), upper           & 0.323141867248518141 & 0.313520510607384062\\
\(C_{4,1}\), upper           & 0.000714961584285773 & 0.000678271934291897\\
\(r\sum C_{j,i}\), upper     & 0.332511894686080244 & 0.330809208762474545\\
\midrule
Difference, lower           & 0.000126641025213001 & 0.000399662962990324\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Lower bounds for \(G/M_q\) before the uniform \(o_D(1)\) term.
The bounds in the second and fourth columns are in units of \(10^{-18}\).}
\label{tab:bands}
\begin{tabular}{@{}lrlr@{}}
\toprule
Range of \(u\) & Lower bound & \hspace{1em}Range of \(u\) & Lower bound\\
\midrule
\([0.915,0.9151]\) & 126641025213001 & \hspace{1em}\([0.921,0.927]\) & 1322016818344361\\
\([0.9151,0.9153]\) & 147834258528978 & \hspace{1em}\([0.927,0.936]\) & 3347485651595699\\
\([0.9153,0.9157]\) & 190027807147246 & \hspace{1em}\([0.936,0.950]\) & 5801455543522528\\
\([0.9157,0.9165]\) & 273644297605036 & \hspace{1em}\([0.950,0.970]\) & 9356597066559066\\
\([0.9165,0.918]\) & 474139477083042 & \hspace{1em}\([0.970,1]\) & 12148371369014755\\
\([0.918,0.921]\) & 770949369108093 & & \\
\bottomrule
\end{tabular}
\end{table}

The smallest entry is \(0.000126641025213001\). It exceeds \(0.00012\),
which proves \eqlink{1} uniformly and gives Theorem~\ref{thm:small}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:classical}]
Use \(D_0=0.46861875\), the direct triple levels from Section~\ref{sec:short}
and \(d_4=0.437360\). With \(r=u=15/16\), Table~\ref{tab:terms} gives
\[
 \begin{aligned}
 &0.998413639688187841-0.667204767962722972-0.330809208762474545\\
 &\hspace{3em}=0.000399662962990324>0.000383 .
 \end{aligned}
\]
All rounding is outward. The uniform \(o_D(1)\) comes from the counting and
distribution estimates above. Taking \(q=1\) and \(I=(Y/4,3Y/4)\) gives
the asserted count with \(p<N^{15/16}\).
\end{proof}

\subsection{The endpoint coefficient}\label{sec:sensitivity}

Fix \(u=0.915\). Denote by \(\mathcal C(d_p,\delta_3,\delta_4)\) the
right side of \eqlink{12} without its \(o(1)\), with \(D_0=u d_p\), less
\(u(C_{3,0}+C_{3,1}+C_{4,1})\). In \eqlink{13} replace each of the
334 levels \(d\) by \(d-\delta_3\), and in \eqlink{14} replace \(d_4\)
by \(d_4-\delta_4\). Thus \(\mathcal C(0.513,0,0)\) is about
\(0.0001683474592\). Using \(0.9151\) for the multiplier of the switched
terms on the first band gives about \(0.0001320115958\) before rounding
the integrals outwards.

\begin{table}[htbp]
\centering
\caption{Signs of the limiting endpoint coefficient under losses in the
prime, triple and quartet levels.}\label{tab:sensitivity}
\begin{tabular}{@{}rrrc@{}}
\toprule
\(d_p\) & \(10^6\delta_3\) & \(10^6\delta_4\) &
Interval containing \(10^8\mathcal C\)\\
\midrule
0.51289954 & 0   & 0   & \((-1.10,-1.09)\)\\
0.51289956 & 0   & 0   & \((2.26,2.27)\)\\
0.513      & 224 & 0   & \((42.75,42.76)\)\\
0.513      & 225 & 0   & \((-32.25,-32.24)\)\\
0.513      & 224 & 224 & \((7.42,7.44)\)\\
0.513      & 225 & 225 & \((-67.74,-67.72)\)\\
\bottomrule
\end{tabular}
\end{table}
The delay equations and \(f_1\le1\le F_1\) give \(f_1\) increasing and
\(F_1\) decreasing in these ranges. Every switched cost increases as its
level decreases. Continuity and the signs in Table~\ref{tab:sensitivity} give the thresholds
in the sensitivity remark.

For a way to reproduce the enclosures, split \eqlink{13} at the level
boundaries, their reflections in \(1/2\), and the intersections of the
affine functions defining \(t_0,t_1\). Skip empty intervals and write
the logarithm as the sum and difference of four logarithms of positive
affine functions. In \eqlink{16} split where \(D_0-av=b\). In
\eqlink{14} integrate the power series of \(G_3'\) through degree 32.
Its alternating remainder after integration is at most \(0.21^{34}/34\),
since \(c_i\le1\).

Subdivide each resulting interval into equal pieces of length at most
\(2^{-10}\). For a piece of half-length \(h\), integrate the degree-16
Taylor polynomial at its midpoint. A coefficient of even degree \(j\)
contributes \(2h^{j+1}/(j+1)\) times that coefficient. To bound the
tail, use the complex circle of radius \(R=1/64\) about the midpoint.
In the triple integrand all four logarithm arguments have real part
greater than \(0.06\) on this disk, since their real values are at
least \(a\) and their slopes have modulus at most two. In the other
integrands the same bound holds for the affine logarithm arguments
after splitting the logarithms in \eqlink{15} and \eqlink{16}.
The polynomial for \(G_3\) has argument of modulus below \(0.27\).
The displayed denominators and \(d-\delta_3,d_4-\delta_4>0.4\) then
bound the absolute value of each scaled integrand by \(10^6\) on its
circle. Cauchy's estimate bounds the error on a piece by
\[
 2h\,10^6\frac{(h/R)^{17}}{1-h/R},\qquad h/R\le1/32 .
\]
The total error from these tails and the polynomial for \(G_3\) is less
than \(10^{-16}\) in each coefficient. The displayed intervals include
this error and outward rounding of the finite arithmetic.

\appendix
\section{An integer certificate for the levels and the final integrals}\label{app:cert}

The first listing gives the 334 triple levels and verifies the inequalities
in \seclink{6} at every vertex of each rectangle. It uses integers in
millionths of the exponent. The second listing applies outward rounding
to the integrals of \seclink{7}. Both listings use the Python 3 standard
library, in one interpreter session. They can be extracted from this TeX
file and run in its directory with the following command.
\begin{Verbatim}[fontsize=\small]
sed -n '/^# BEGIN CERTIFICATE$/,/^# END CERTIFICATE$/p' main.tex |
  nice -n 10 python3 -I -B -
\end{Verbatim}

\subsection{Bounds for logarithms and Euler's constant}

For logarithms set \(Q_0=10^{46}\) fixed-point units. Reduce \(p/q\ge1\) to \(2^s(i/256)y\)
with \(256\le i<512,\ 1\le y<1+1/i\). For each remaining log use \(2\operatorname{atanh}x\),
\(x=(y-1)/(y+1)\), with \(0\le x\le1/3\), also for \(\log 2\) and the anchors. Initialize the
scaled power by flooring \(Q_0x\) and form successive odd powers by multiplying by \(\lfloor
Q_0x^2\rfloor/Q_0\) and flooring. If the preceding power error, in units of \(Q_0^{-1}\), is
below 2, the new error is at most \(2/9+1/3+1<2\). Flooring its division by the odd degree
adds less than one further unit. The program checks there are at most 64 positive terms. Once
the stored power is zero, the sum of all remaining odd powers, even before division by their
degrees, is at most \(2/(1-1/9)\) units. The error after doubling is
at most \(2(64\cdot3+2/(1-1/9))<512\) units. Raising the lower
logarithm by 512 units therefore gives an upper bound. Combining the shift and two
logarithms costs at most \(512(s+2)\) units. Equality \(p=q\) is handled exactly.

For \(E=2\exp\gamma\), let \(n=4096,\ m=16\). Compute rational coefficients of
\(P_m(x)=\sum_{j=1}^m b_j x^j\) by matching
\[
 P_m(x)-P_m(x/(1+x))=\log(1+x)-x/(1+x)+O(x^{m+2}).
\]
At degree \(h=2,\ldots,m+1\), the target is \((-1)^{h-1}(1/h-1)\). The coefficient from
\(b_j\) for \(j<h\) is \((-1)^{h-j+1}\binom{h-1}{j-1}\). In particular the next unknown
\(b_{h-1}\) has coefficient \(h-1\). On \(|x|=1/2\) the residual is bounded by
\(C_\gamma=2+2\sum_j|b_j|\), since \(|x/(1+x)|\le1\) and \(|\log(1+x)|\le\log2\). Cauchy's
estimate bounds its power coefficients by \(C_\gamma2^h\). They vanish through degree \(m+1\).
At \(x=1/t,\ t\ge n\), bound the geometric tail by \(2^{m+3}C_\gamma/t^{m+2}\). Summing and
telescoping both the polynomial and the exact identity for \(H_n-\log n-\gamma\) gives
\[
 |H_n-\log n-\gamma-P_m(1/n)|\le
 \frac{2^{m+3} C_\gamma}{(m+1)(n-1)^{m+1}} .
\]
Use the resulting lower and upper \(\gamma\) and the exponential series through degree 64,
rounded in the corresponding directions. The positive tail is at most \(2/65!\) for
\(0<\gamma<1\). Finally multiply by 2. All remaining arithmetic uses exact fractions or
directed integer division. Output ticks are \(10^{-18}\). There are 36,000 rectangles for each
original integral, an outer triple mesh of \(1/(2\cdot10^6)\) and 3,600 quartet rectangles.
The check at \(15/16\) uses 24,000 and 2,800 for the original and quartet counts and the same
triple mesh.

\subsection{Levels and tests at the vertices}

\begin{Verbatim}[fontsize=\footnotesize]
# BEGIN CERTIFICATE
from itertools import product

M = 10**6
# Exact switched levels in increasing order of the shorter split.
levels = list(map(int, """
423337 423484 423581 423728 423875 423972 424119 424266 424412 424510 424656
424802 424900 425047 425193 425242 425242 425242 425242 425242 425242 425242
425242 425242 425242 425242 425242 425242 425242 425242 425242 425242 425242
425242 425242 425242 425242 425242 425242 425242 425242 425242 425242 425242
425242 425242 425242 425242 425242 425242 425242 425242 425242 425242 425242
425242 425242 425242 425242 425242 425242 425242 425242 425242 425242 425242
425242 425242 425242 425242 425242 425242 425339 425486 425632 425779 425974
426120 426267 426413 426560 426706 426853 427000 427146 427293 427440 427586
427732 427878 428074 428221 428367 428513 428659 428806 428953 429099 429245
429392 429538 429685 429831 429978 430174 430320 430467 430613 430760 430906
431052 431199 431346 431492 431638 431784 431931 432078 432273 432419 432565
432712 432859 433005 433152 433299 433445 433592 433738 433885 434031 434177
434373 434519 434666 434812 434958 435105 435252 435398 435544 435690 435837
435984 436130 436277 436472 436619 436766 436912 437058 437205 437351 437400
437498 437547 437644 437693 437791 437839 437937 437986 438083 438132 438181
438279 438328 438425 438474 438572 438620 438718 438767 438864 438913 439011
439060 439109 439206 439255 439353 439402 439500 439549 439646 439695 439793
439842 439940 439988 440037 440135 440183 440281 440330 440427 440476 440574
440623 440721 440769 440867 440916 441013 441062 441111 441208 441257 441355
441404 441502 441550 441648 441697 441794 441843 441940 441989 442038 442136
442185 442283 442331 442429 442576 442674 442820 442967 443065 443211 443308
443455 443552 443699 443797 443943 444089 444187 444333 444431 444578 444675
444822 444968 445065 445212 445310 445456 445554 445701 445799 445945 446092
446190 446336 446433 446580 446677 446824 446922 447068 447214 447312 447458
447556 447703 447800 447947 448093 448190 448337 448435 448581 448679 448826
448924 449070 449217 449315 449461 449558 449705 449802 449949 450047 450193
450339 450437 450583 450681 450828 450925 451072 451218 451315 451462 451560
451706 451804 451951 452049 452195 452342 452440 452586 452683 452830 452927
453074 453172 453318 453464 453562 453708 453806 453953 454050 454197 454343
454440 454587 454685 454831 454929 455076 455174 455320 455467 455613 455711
455808 455955 456052 456199
""".split()))
assert len(levels) == 334 and (min(levels),max(levels)) == (423337,456199)

def squared_margin(h, lo, hi, d, cap, mode, minimum):
    """Accept a fixed method and cap only if one bin width works on the whole cell."""
    outer=d-cap
    theta=h-500130
    if not (0 < theta-outer <= cap < d):
        return None
    zmax=50+d+cap+hi-h
    m=2 if mode=='direct2' else 1
    direct=mode.startswith('direct')
    smooth=(mode=='smooth')
    if smooth:
        bins=[0]
    else:
        bins=[m*cap-zmax-100]
        if direct:
            bins.append(0)
    shift=(2 if smooth else 4)*max(0,zmax)+100
    for beta in bins:
        if beta<0:
            continue
        # Each exponent margin is multiplied by eight, including curvature eighths.
        worst=M*8
        for v,f,r,s in product((lo,hi),(0,50),(0,outer),(theta-outer,cap)):
            j=v-f-1
            z=f+r+2*s+v-h
            tau=M-h
            terms=[8*(h+v-M-f-r-1),8*s,8*(j-s),8*(h-f-r-2*s-1)]
            if direct:
                c=r+(2+m)*s
                terms += [4*(m*s-z-beta),2*c-8*z,4*j-2*c-8*z-2*max(0,tau-beta)]
            elif smooth:
                c=r+s
                terms += [8*(j-s-shift),4*shift-8*z,2*c-8*z,
                          4*j-2*c-8*z-2*max(0,tau+s+shift-j)]
            else:
                p,c=(2*s,r+s) if mode=='moving' else (r,3*s)
                terms += [4*(s-z-beta),8*(j-p-shift),2*shift-8*z,c-8*z,
                          2*j-c-8*z-max(0,tau+p+shift-j-beta)]
            worst=min(worst,*terms)
            if worst<minimum:
                break
        if worst>=minimum:
            return worst
    return None

def witness(h, lo, hi, d, mark, mode, minimum):
    """Check the finite list of trial terminal-cap exponents in millionths."""
    pivot=d-lo+M-h+50
    caps=[pivot+i for i in (80,160,300,650,1200,2400,4300,7600,12500,20500,32500)]
    caps += [(4*M-7*lo-50)//12+i for i in (160,300,650,1200)]
    caps += [d-mark-120,d-mark-900]
    for cap in caps:
        if max(cap,d-cap)<mark:
            continue
        gain=squared_margin(h,lo,hi,d,cap,mode,minimum)
        if gain is not None:
            return gain
    raise ValueError((h,lo,hi,d,mode))

def cells(start, end, step):
    for lo in range(start,end,step):
        yield lo,min(end,lo+step)

prime=[]
for lo,hi in cells(310494,379006,160):
    prime.append(witness(999990,lo,hi,513000,310000,'smooth',200))
for i,(lo,hi) in enumerate(cells(378994,500000,160)):
    if i<203:
        mode='moving'
    elif i<534 or 538<=i<546:
        mode='direct1'
    else:
        mode='direct2'
    prime.append(witness(999990,lo,hi,513000,310000,mode,200))
# Switched level indices and mode cut points are zero-based.
switched=[]
for i,(lo,hi) in enumerate(cells(333000,500000,500)):
    mode='outer' if i<72 else 'moving' if i<222 else 'direct1' if i<249 else 'direct2'
    switched.append(witness(914990,lo,hi,levels[i],0,mode,155))
assert len(prime)==1186 and len(switched)==334
print('prime and triple cells, corners, certified least margins in eighth-millionths')
print(len(prime),len(switched),16*(len(prime)+len(switched)),min(prime),min(switched))

# The shorter 15/16 calculation uses a single direct completion without binning.
g=937490
short_levels=[]
short_margins=[]
for lo,hi in cells(333000,500000,500):
    d=max(437360,(12*g-8*M+5*lo)//12-400)
    if d>437360:
        d+=40  # Increase only the terminal cap on the direct cells.
    short_levels.append(d)
    if d==437360:
        continue
    rho=lo-(M-g)-50-300
    cap=d-rho
    assert 0<437360-rho<=cap
    for v,f,r,s in product((lo,hi),(0,50),(0,rho),(437360-rho,cap)):
        j=v-f-1
        z=f+r+2*s+v-g
        c=r+4*s
        short_margins.append(min(4*(g+v-M-f-r-1),4*s,4*(j-s),4*(g-f-r-2*s-1),
                                 2*(2*s-z),c-4*z,2*j-c-4*z-(M-g)))
assert len(short_margins)==3168 and min(short_margins)==568
print('15/16 direct corners and least margin in fourth-millionths',
      len(short_margins),min(short_margins))
# END CERTIFICATE
\end{Verbatim}

\subsection{Directed bounds for the integrals}

\begin{Verbatim}[fontsize=\footnotesize]
# BEGIN CERTIFICATE
from fractions import Fraction as Q
from math import comb, factorial

precision=10**46
ticks=10**18
a,b=93000,283500

def ceiling(p, q):
    return -((-p)//q)

def exact_log_part(p, q):
    # Lower fixed-point bound for 2 atanh(p/q), 0 <= p/q <= 1/3.
    assert 0<=3*p<=q
    power=precision*p//q
    square=precision*p*p//(q*q)
    total,degree=0,1
    while power:
        total+=power//degree
        power=power*square//precision
        degree+=2
    assert degree<=129
    return 2*total

logtwo=exact_log_part(1,3)
anchors=[exact_log_part(i-256,i+256) for i in range(256,512)]

def log_bound(p, q, upper):
    # Decompose p/q into a power of 2, a table anchor and a short residual.
    assert p>=q>0
    if p==q:
        return 0
    shift=p.bit_length()-q.bit_length()
    if p<q<<shift:
        shift-=1
    q<<=shift
    i=256*p//q
    value=shift*logtwo+anchors[i-256]+exact_log_part(256*p-i*q,256*p+i*q)
    return value+(512*(shift+2) if upper else 0)

def logq(x, upper):
    return log_bound(x.numerator,x.denominator,upper)

def floor_scaled(x, scale):
    return x.numerator*scale//x.denominator

def ceil_scaled(x, scale):
    return ceiling(x.numerator*scale,x.denominator)

def euler_factor():
    # Polynomial p(x)-p(x/(1+x)) matches log(1+x)-x/(1+x) through degree 17.
    n,m=4096,16
    coeff=[Q(0)]
    for h in range(2,m+2):
        target=(-1)**(h-1)*(Q(1,h)-1)
        matched=sum(coeff[j]*(-1)**(h-j+1)*comb(h-1,j-1) for j in range(1,h-1))
        coeff.append((target-matched)/(h-1))
    size=2+2*sum(map(abs,coeff))
    tail=2**(m+3)*size/((m+1)*(n-1)**(m+1))
    corrected=(sum(Q(1,i) for i in range(1,n+1))
               -sum(c*Q(1,n)**j for j,c in enumerate(coeff)))
    low=floor_scaled(corrected-Q(log_bound(n,1,True),precision)-tail,precision)
    high=ceil_scaled(corrected-Q(log_bound(n,1,False),precision)+tail,precision)
    assert 0<low<high<precision
    lo=hi=term_lo=term_hi=precision
    for i in range(1,65):
        term_lo=term_lo*low//(precision*i)
        term_hi=ceiling(term_hi*high,precision*i)
        lo+=term_lo
        hi+=term_hi
    hi+=ceiling(2*precision,factorial(65))
    assert hi-lo<10**9
    return 2*lo,2*hi

Elo,Ehi=euler_factor()

def original(D, n):
    # Equation (15). D is the prime-side absolute level, in N-millionths.
    s=D/a
    assert 5<s<6
    den=n*s.denominator
    step=s.numerator-4*s.denominator
    lower=0
    for left in range(3*den,3*den+n*step,step):
        right=left+step
        first=log_bound(left-2*den,den,False)
        second=log_bound((s.numerator-s.denominator)*n,right,False)
        lower+=first*second*den*ticks//(precision**2*(right-den))
    base=Q(logq(s-1,False),precision)+Q(step*lower,den*ticks)
    return floor_scaled(Q(Elo,precision)*base/s,ticks)

def marks(D, n):
    # Equation (16), including its one-half coefficient.
    top=(D-a)/a
    assert 3<top<5 and (D-b)/a>1
    den=n*top.denominator
    step=top.numerator-3*top.denominator
    def ratio(t):
        return logq(t*(D-a)/(a*(D-t)),True)
    extra=0
    for left in range(3*den,3*den+n*step,step):
        right=left+step
        end=min(b,D-a*Q(left,den))
        x=log_bound(right-2*den,den,True)
        extra+=ceiling(x*ratio(end)*den*ticks,precision**2*(left-den))
    base=Q(ratio(b),precision)+Q(step*extra,den*ticks)
    return ceil_scaled(Q(Ehi,precision)*a*base/(2*D),ticks)

def triples(one_mark, table):
    # Equation (13). l,r are the endpoints in units of 1/U for the largest exponent.
    mesh=2
    U=mesh*M
    aa,bb=mesh*a,mesh*b
    stop=U-bb-(aa if one_mark else bb)
    total=0
    for l in range(U//3,stop):
        r=l+1
        # The least-factor endpoints and R are stored in twice the outer mesh units.
        t0=2*max(aa if one_mark else bb,U-2*r)
        t1=min(U-l,2*(U-l-bb),2*bb if one_mark else 2*U)
        if t1<=t0:
            continue
        R=2*(U-r)
        # Both sides of the shorter split may meet this interval of table indices.
        j=(min(l,U-r)-333000*mesh)//(500*mesh)
        k=min(333,(min(r,U-l,U//2)-333000*mesh)//(500*mesh))
        assert 0<=j<=k and 0<t0<t1<R
        d=min(table[j:k+1])
        logarithm=log_bound(t1*(R-t0),t0*(R-t1),True)
        total+=ceiling(Ehi*a*U*logarithm*ticks,(1+one_mark)*d*l*(U-r)*precision**2)
    return total

def quartets(d, n):
    # Equation (14). Each coefficient already includes integration of its monomial.
    coeff=[(-1)**(i-1)*sum(Q(1,j*2**(i-j+1)) for j in range(1,i+1))/(i+1)
           for i in range(1,10)]
    step=Q(M-3*b-a,n)
    total=0
    for i in range(n):
        t=a+i*step
        z=(M-t)/b-3
        assert 0<=z<Q(21,100)
        polynomial=Q(0)
        for c in reversed(coeff):
            polynomial=c+z*polynomial
        mass=step*a*M*z*z*polynomial/(2*t*(M-t-step)*d)
        total+=ceil_scaled(Q(Ehi,precision)*mass,ticks)
    return total

bands=[915000,915100,915300,915700,916500,918000,921000,927000,936000,
       950000,970000,1000000]
def subtract(intervals, relative_level, table, d4, n, n4):
    # Charge every reflected price at the right endpoint of the u-band.
    costs=(triples(0,table),triples(1,table),quartets(d4,n4))
    print('upper zero-mark triple, one-mark triple and one-mark quartet',*costs)
    outcomes=[]
    for l,r in intervals:
        D=relative_level*Q(l,M)
        lower=original(D,n)
        debit=marks(D,n)
        net=lower-debit-ceiling(r*sum(costs),M)
        outcomes.append(net)
        print(l,r,lower,debit,net)
    return min(outcomes)

main=subtract(zip(bands,bands[1:]),513000,levels,414860,36000,3600)
short=subtract([(937500,937500)],499860,short_levels,437360,24000,2800)
print('least net in units of 1e-18, full range and 15/16',main,short)
assert main>120_000_000_000_000 and short==399_662_962_990_324
# END CERTIFICATE
\end{Verbatim}

\pdfbookmark[1]{References}{biblio}

\end{document}